\documentclass[11pt,a4paper]{article}
\usepackage[width=168mm,top=19mm,bottom=20mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,enumitem,microtype}
\usepackage{xcolor,tikz,titlesec}
\titlespacing*{\section}{0pt}{2.35ex plus .5ex minus .25ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.9ex plus .2ex}
\definecolor{link}{rgb}{0.06,0.18,0.39}
\usepackage[colorlinks,allcolors=link,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Jie Ma and Shengjie Xie},pdftitle={An improved bound for the triangle removal lemma}}
\usepackage{booktabs,mathtools}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.3em,itemsep=3pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\algdouble}{\hrule height .45pt\kern 1.6pt\hrule height .45pt\relax}
\newenvironment{algorithmblock}{%
  \par\addvspace{.8\baselineskip}\noindent
  \begin{minipage}{\linewidth}
  \algdouble\vspace{.5\baselineskip}
  \setlength{\parindent}{0pt}\ignorespaces
}{%
  \par\vspace{.5\baselineskip}\algdouble
  \end{minipage}\par\addvspace{.8\baselineskip}\ignorespacesafterend
}
\newcommand{\algstep}[2]{\par\addvspace{.45\baselineskip}\noindent\textit{#1.\enspace #2.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\operatorname{av}}
\newcommand{\EE}{\mathbf E}
\newcommand{\PP}{\mathbf P}
\newcommand{\one}{\mathbf 1}
\newcommand{\TT}{\mathcal T}

\newcommand{\X}{\mathcal X}
\newcommand{\xx}{\mathbf x}
\newcommand{\zz}{\mathbf z}
\newcommand{\tr}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathcal H}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Proj}{proj}
\newcommand{\suppo}{\operatorname{O}}
\newcommand{\inn}{\operatorname{I}}
\newcommand{\amb}{\mathfrak d}
\newcommand{\area}{\mu}
\newcommand{\Yn}{\widetilde Y}
\newcommand{\Zn}{\widetilde Z}

\newcommand{\asgn}{\mathcal D}
\newcommand{\width}{\mathsf w}
\newcommand{\costr}{\mathsf r}
\newcommand{\sizec}{\mathsf d}

\newcommand{\topic}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}

\begin{document}

\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
{\LARGE\bfseries An improved bound for the triangle removal lemma\par}
\bigskip
{\large Jie Ma\footnote{School of Mathematical Sciences, University of
Science and Technology of China, Hefei 230026, China, and Yau Mathematical
Sciences Center, Tsinghua University, Beijing 100084, China.
Email: \href{mailto:jiema@ustc.edu.cn}{\texttt{jiema@ustc.edu.cn}}.}
\qquad Shengjie Xie\footnote{School of Mathematical Sciences, University
of Science and Technology of China, Hefei, Anhui, 230026, China.
Email: \href{mailto:jeff_776532@mail.ustc.edu.cn}{\texttt{jeff\_776532@mail.ustc.edu.cn}}.}\par}
\end{center}

\begin{abstract}
We obtain an exponential bound for the triangle removal lemma by showing
that every $n$-vertex graph requiring the deletion of at least $\eps n^2$
edges to become triangle-free contains at least $2^{-(C/\eps)^C}n^3$
triangles, where $C>0$ is an absolute constant.
This yields $f_3(n,6,3)=O(n^2/(\log n)^c)$ for some absolute constant
$c>0$ in the Ruzsa--Szemer\'edi $(6,3)$-problem.
A key ingredient is a weighted separation lemma for matrices, which we
derive from OpenAI's results on Euclidean tensor geometry and apply to
edge-disjoint matchings.
\end{abstract}

\section{Introduction}\label{sec:intro}

The triangle removal lemma arose from a problem of Brown, Erd\H{o}s
and S\'os~\cite{BES,BES2} on triple systems. Let $f_3(n,6,3)$ denote the
maximum number of edges in a $3$-uniform hypergraph on $n$ vertices in
which any three distinct edges span at least seven vertices.
Ruzsa and Szemer\'edi~\cite{RS} proved that $f_3(n,6,3)=o(n^2)$.
Their argument also gives the \emph{triangle removal lemma}, which
states that every graph on $n$ vertices with $o(n^3)$ triangles can
be made triangle-free by deleting $o(n^2)$ edges. For a survey of
removal lemmas and their applications, see Conlon and Fox~\cite{CF}.

In this paper we study the quantitative dependence in the triangle
removal lemma. For sufficiently small $\eps>0$, let $\delta(\eps)$ be
the largest $\delta$ such that every $n$-vertex graph requiring the
deletion of at least $\eps n^2$ edges to become triangle-free contains
at least $\delta n^3$ triangles. All graphs are simple and we count
unordered triangles. Throughout, $\log$ denotes the logarithm to base two.

The proof via Szemer\'edi's regularity lemma~\cite{Sz} bounds
$1/\delta(\eps)$ by a tower of twos of height polynomial in $1/\eps$.
Gowers~\cite{Gowers} showed that a tower-type bound is necessary for
the number of parts in the regularity lemma. In 2011, Fox~\cite{Fox}
gave a proof of the graph removal lemma which avoids the regularity
lemma and reduces the height of the tower to $O(\log(1/\eps))$.

In the other direction, Ruzsa and Szemer\'edi~\cite{RS} used
Behrend's construction~\cite{Behrend} of sets containing no nontrivial
three-term arithmetic progression to obtain
\[
                1/\delta(\eps)\ge 2^{\Omega((\log(1/\eps))^2)} .
\]
Subsequent improvements to the constant in the exponent came from
the study of corner-free sets by Green~\cite{Green} and from a
construction of Hunter~\cite{Hunter}. In particular, a polynomial
bound on $1/\delta(\eps)$ is impossible.

We show that a single exponential in a polynomial in $1/\eps$ suffices.

\begin{theorem}\label{thm:removal}
There is an absolute constant $C>0$ such that the following holds for
$0<\eps\le 1$. If at least $\eps n^2$ edges must be deleted from an
$n$-vertex graph $G$ to destroy all its triangles, then the number $T$ of
triangles of $G$ satisfies
\begin{equation}\label{eq:removal}
                 T\ge 2^{-(C/\eps)^C}n^3 .
\end{equation}
\end{theorem}

We first record what this gives for a packing of triangles in a graph
which may contain additional triangles.

\begin{cor}\label{cor:packing}
Let $0<\delta\le 1/4$. If an $n$-vertex graph with at most $\delta n^3$
triangles contains $m$ pairwise edge-disjoint triangles, then
\[
                  m\le\frac{Cn^2}{(\log(1/\delta))^{1/C}},
\]
where $C$ is the constant in Theorem~\ref{thm:removal}.
\end{cor}
\begin{proof}
We may assume $m>0$. Each deletion destroys at most one of the $m$
specified triangles. By Theorem~\ref{thm:removal} with $\eps=m/n^2$,
\[
     2^{-(Cn^2/m)^C}\le\delta,\qquad
     \log(1/\delta)\le (Cn^2/m)^C.
\]
Rearranging proves the claim.
\end{proof}

We next return to the $(6,3)$-problem. Erd\H{o}s, Frankl and
R\"odl~\cite{EFR} extended the theorem of Ruzsa and Szemer\'edi to
$r$-uniform hypergraphs. For each fixed $r\ge3$, an $r$-uniform
hypergraph on $n$ vertices in which any three edges span more than
$3r-3$ vertices has $o(n^2)$ edges. For $r=3$, the following
quantitative estimate follows from Corollary~\ref{cor:packing}.

Let $M(n)$ be the maximum size of a family of pairwise edge-disjoint
triangles on $n$ vertices whose union contains no other triangle.
Thus any $M(n)+1$ pairwise edge-disjoint triangles on $n$ vertices
force an additional triangle in their union.

\begin{cor}\label{cor:rs}
There is an absolute constant $c>0$ such that, for all sufficiently
large $n$,
\begin{equation}\label{eq:rs}
             M(n)+1\le \frac{n^2}{(\log n)^c},\qquad
             f_3(n,6,3)=O\left(\frac{n^2}{(\log n)^c}\right).
\end{equation}
\end{cor}

\begin{proof}
The union of an extremal family has exactly $M(n)\le n^2$ triangles.
Apply Corollary~\ref{cor:packing} with $\delta=1/n$ to get
$M(n)\le Cn^2/(\log n)^{1/C}$. For any fixed $0<c<1/C$, this gives
the first bound in \eqref{eq:rs} for all sufficiently large $n$.

In the hypergraph, each pair belongs to at most two edges. Choose an
edge and delete it together with all edges sharing a pair with it.
At most four edges are deleted at each step. The chosen triples give
edge-disjoint triangles. An additional triangle would use pairs from
three distinct chosen triples, whose union would have at most six
vertices. Thus $f_3(n,6,3)\le 4M(n)$.
\end{proof}

The largest number of edges in an $n$-vertex graph in which every
edge lies in exactly one triangle is $3M(n)$. In this notation,
Hunter's construction~\cite[Theorem~1 and the optimization on p.~3]{Hunter}
gives
\[
          M(n)\ge n^2\,2^{-(2\sqrt{\log(4/3)}+o(1))\sqrt{\log n}} .
\]
There remains a considerable gap between this bound and
Corollary~\ref{cor:rs}. An estimate of the form
$1/\delta(\eps)\le 2^{O(1/\eps)}$ would give $M(n)=O(n^2/\log n)$.

The starting point of our proof is the induced matching formulation
of the Ruzsa--Szemer\'edi theorem. A matching is \emph{induced} if the graph induced by its
endpoints has no further edges. The induced matching theorem states
that an $n$-vertex graph which is the union of at most $n$ induced
matchings has $o(n^2)$ edges~\cite{RS,CF}. In the tripartite setting
of Section~\ref{sec:statement}, the extra edges among the endpoints
of a matching correspond exactly to additional triangles through
one vertex. To treat matchings with additional edges, we prove a weighted
separation lemma for matrices (Lemma~\ref{lem:sep}). Its proof uses
OpenAI's results on Euclidean tensor geometry~\cite{OAI}.

\section{Outline of the proof}\label{sec:statement}

\subsection{A tripartite formulation}
We use
$\E_{x\in X} f(x)=|X|^{-1}\sum_{x\in X}f(x)$ for a uniform average,
omitting the set when it is understood. Multiple subscripts mean that
we average independently over the indicated sets. We reserve $\EE$ and
$\PP$ for expectations and probabilities in random choices.

Let $X,Y,Z$ be disjoint sets of size $n$. Let
$\varnothing\ne\TT\subseteq X\times Y\times Z$ be a family of
\emph{designated triangles} in which any two coordinates determine
the third, whenever it exists. Write $A(x,y),B(x,z),C(y,z)$ for the
indicators of its three projections. Put
\[
            \sigma_0=|\TT|/n^2,\qquad \Delta=\E_{x,y,z} A(x,y)B(x,z)C(y,z).
\]
Thus $\Delta n^3$ counts all triangles in the union of the designated
triangles, including those outside $\TT$.

\begin{prop}\label{thm:main}
Let $a_0=2+\log(1/\sigma_0)$. There is an absolute constant $C_0$ such that
\begin{equation}\label{eq:main}
                         \Delta\ge 2^{-2^{C_0 a_0}} .
\end{equation}
\end{prop}

\begin{proof}[Proof of Theorem~\ref{thm:removal} assuming Proposition~\ref{thm:main}]
Take a maximal family of $m$ edge-disjoint triangles of $G$. The $3m$
edges used by the family meet every triangle, so $m\ge\eps n^2/3$.
Take three copies of the vertex set and put all six orderings of each
chosen triangle into $\TT$. A pair of vertices in different parts
determines at most one designated triangle. Every triangle in the
tripartite graph projects to three distinct vertices of $G$. Hence
\[
  \sigma_0=6m/n^2\ge 2\eps,\qquad
  \frac{6T}{n^3}\ge\Delta\ge 2^{-(4/\sigma_0)^{C_0}}.
\]
Increasing the absolute constant gives \eqref{eq:removal}.
\end{proof}

\subsection{Where the matchings enter}
Fix $x\in X$. The pairs $yz$ with $(x,y,z)\in\TT$ form a matching
$P_x$ between $Y$ and $Z$, and the matchings for different $x$ are
edge-disjoint. If $Y_x,Z_x$ are its endpoint sets, the extra triangles
through $x$ are exactly the edges of $C[Y_x,Z_x]$ outside $P_x$.
For instance, take
\[
 C=\begin{pmatrix}1&1&0\\0&1&1\\0&0&1\end{pmatrix},
 \qquad Y_x=Z_x=\{1,3\},\qquad
 C[Y_x,Z_x]=\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
Here $P_x$ consists of the two diagonal entries. For vectors $v,u$
supported on the indicated rows and columns,
$v^\tr C u=v_1u_1+v_3u_3$. This form has rank two, while
$v^\tr P_{x'}u=0$ for every $x'\ne x$. One pair of spaces therefore
separates $P_x$ from \emph{all} the other matchings at once.

The difficulty is that the endpoint sets can depend arbitrarily on $x$.
We start with every endpoint allowed, and progressively restrict the
sets of candidates by linear equations over $\R$. We count a candidate
whenever its coordinate can be nonzero in a solution. We retain a
designated triangle only when each of its two unit vectors is available
separately. These conditions differ even for the line $\R(1,1)$.

\subsection{What one step must accomplish}
Suppose for a moment that the three parts stay fixed. Let $p,q$ be
the numbers of candidate pairs on $X\times Y,X\times Z$, respectively,
divided by $n^2$, and let $\sigma$ be the number of retained designated
triangles divided by $n^2$. Since no pair is repeated, $p,q\ge\sigma$.
Thus $\Phi=\log(pq/\sigma^3)\ge0$. If a step keeps fractions $u,v$
of the candidate pairs and a fraction $\theta$ of the designated
triangles, its gain is
\[
     \log\frac{pq}{\sigma^3}
        -\log\frac{(up)(vq)}{(\theta\sigma)^3}
         =\log\frac{\theta^3}{uv}.
\]
For example, keeping half of one candidate set
and almost all designated triangles gives a decrease close to one.
For large $K$, keeping just $K^{-2}$ of the triangles is useful if we can confine
their endpoints on one side to a fraction $2^{-K/2}$ of the candidates.
The gain is then at least $K/2-6\log K$.

\begin{algorithmblock}
\algstep{1}{Prepare the two sides}
Balance the candidate sets by adjusting the number of copies.
On each side save a space containing the unit vectors of all
remaining candidates.
\algstep{2}{Assign weights}
For each index, use a quadratic penalty to assign weights to the
candidate triangles. Their total weight determines the next step.
\algstep{3}{Restrict one side}
If the total weight is small, use a common sample to find a small set
of candidates containing many designated endpoints. Otherwise, mark
candidates on the two sides alternately. A designated triangle is hit
when one of its endpoints is marked. If a round hits many triangles
for the first time, keep only the points marked in this round and
missed on the previous visit to the same side. If no such round occurs,
one of the last two rounds removes a fixed fraction of the candidates
on its side while leaving almost all designated triangles intact.
\algstep{4}{Record the restriction}
Keep only the equations needed for the chosen outcome. The decrease
in the potential determines how large the next sample may be.
\end{algorithmblock}

The point of measuring the decrease is that the costs of successive
restrictions can be very different. An expensive restriction has to
give a correspondingly large decrease. The total available decrease
is $3\log(1/\sigma_0)$. We shall bound the logarithm of the required
sample size by an exponential in this total, hence by a polynomial in
$1/\sigma_0$. This is the source of the single exponential in
Theorem~\ref{thm:removal}.

For each change to a system of equations we track its rank, its diagonal
width and the number of distinct labels on the diagonal. In
Section~\ref{sec:sep} we state the weighted separation lemma and derive
an estimate for matchings. Assuming this lemma, we prove
Proposition~\ref{thm:main} in Sections~\ref{sec:start}--\ref{sec:costend}.
We prove the lemma in Sections~\ref{sec:prune}--\ref{sec:geom}.

\section{Separating matchings by linear equations}\label{sec:sep}

\subsection{The matrix estimate}
For a positive integer $m$ write $[m]=\{1,\ldots,m\}$. All matrices
and vector spaces in this paper are over $\R$.
For each $x\in[m]$ let $H_x,C_x$ be real $D$ by $D$ matrices. Write
\[
                      U_x=\ker H_x,\qquad V_x=\ker H_x^\tr .
\]
Let $r_x$ be the rank of the form $v^\tr C_xu$ on $V_x\times U_x$.
Equivalently, $r_x=\rk(R^\tr C_xS)$ if the columns of $R,S$ are bases
of $V_x,U_x$, respectively. We allow a few additional equations to
exclude the other forms. More precisely, suppose that
$V'_x\subseteq V_x$ and $U'_x\subseteq U_x$ satisfy
\begin{equation}\label{eq:vanish}
            v^\tr C_z u=0 \qquad
          (v\in V'_x,\ u\in U'_x,\ z\ne x).
\end{equation}
The total number of independent additional equations is
\[
            e_x=\dim V_x-\dim V'_x+\dim U_x-\dim U'_x .
\]

We impose a restriction on how $H_x$ depends on $x$. Write
\begin{equation}\label{eq:decomp}
 H_x=H_*+\sum_{\ell=1}^L B_{\ell,x},\qquad
        B_{\ell,x}=F_\ell D_{\ell,x}K_\ell,\qquad L\ge1.
\end{equation}
Here $H_*,F_\ell,K_\ell$ are fixed, and $D_{\ell,x}$ is diagonal
of order at most $W_\ell D$, where $W_\ell>0$ may be smaller than one.
Each diagonal position $i$ has a fixed label $\lambda_\ell(i)$.
Its entry is an arbitrary function of $x$ and $\lambda_\ell(i)$.
We call this function a table. There are at most $2^{s_\ell}$ labels
for table $\ell$, where $s_\ell\ge0$. For example, a diagonal of length
$10^4$ using only eight labels has $s_\ell=3$. The matrices $C_x$
are arbitrary.

\begin{lemma}[Weighted separation]\label{lem:sep}
Suppose that \eqref{eq:vanish} and \eqref{eq:decomp} hold and that
\[
    \beta=\E_x r_x/D>0,\qquad \E_x e_x\le \beta D/4096 .
\]
For each $\ell$, suppose that $\rk B_{\ell,x}\le d_\ell D$ for every
$x$. Put
\[
      \Gamma=1+\log(1/\beta),\qquad
      g_\ell=1+\max\{0,\log(W_\ell/\beta)\},\qquad
      a_\ell=\sqrt{g_\ell(s_\ell+g_\ell)}+\Gamma .
\]
Then, for an absolute constant $C$,
\begin{equation}\label{eq:sep}
       \log m\ \le\ C
       \left(\sum_{\ell=1}^L(1+d_\ell/\beta)a_\ell\right)^2 .
\end{equation}
\end{lemma}

The distinction between rank, diagonal width and number of labels
will be important. Reusing a table increases the first two bounds,
but its set of labels stays the same. If $W_\ell D$ is comparable
to the average restricted rank, then $g_\ell=O(1)$ even for large $D$.
The calculation in Section~\ref{sec:cost} explains how this dependence
on the width arises when we sum over the possible positions of a term.

\subsection{Candidate coordinates}
For $A\subseteq Y$ identify $\R^A$ with the coordinate subspace of
$\R^Y$ supported on $A$. For a subspace $S\subseteq\R^Y$, let
\[
    \suppo(S)=\{y:\exists v\in S,\ v_y\ne0\},\qquad
    \inn(S)=\{y:e_y\in S\},\qquad
    \amb(S)=|\suppo(S)\setminus\inn(S)|.
\]
Here $e_y$ is the $y$th standard basis vector. The outer set $\suppo(S)$
counts candidates. The inner set $\inn(S)$ protects designated endpoints.
We first show how to reduce the gap $\amb(S)$ without losing any of
these endpoints.

\begin{lemma}\label{lem:generic}
If $L(t)=L_0+\sum_j t_jL_j$ has maximum rank in this family at $t$,
then for every $v\in\ker L(t)^\tr$ and $u\in\ker L(t)$,
\begin{equation}\label{eq:der}
                       v^\tr L_j u=0\qquad\text{for every }j .
\end{equation}
For a generic invertible diagonal matrix $D_1$,
\begin{equation}\label{eq:sand}
           \suppo(S\cap D_1 S)\subseteq\inn(S+D_1 S).
\end{equation}
The same $D_1$ works for any prescribed finite family of spaces.
\end{lemma}
\begin{proof}
If $v^\tr L_ju\ne0$, choose bases giving a nonsingular block of order
$\rk L(t)$ and border it by the row and column corresponding to $v,u$.
On varying $t_j$, the linear coefficient in the determinant of the
bordered block is the old determinant times $v^\tr L_ju$. This contradicts
maximality.

Let $P$ have as columns a basis of $S$ and choose $D_1$ to maximize
the rank of $[P\ \ D_1P]$. For $v=D_1a\in S\cap D_1S$ with $a\in S$,
the relation $v-D_1a=0$ gives a right kernel vector. Each
$l\perp S+D_1S$ lies in the left kernel. Apply \eqref{eq:der} to the
$y$th diagonal entry to get $l_ya_y=0$. If $v_y\ne0$, then $a_y\ne0$,
so every such $l$ has $l_y=0$ and $e_y\in S+D_1S$.
Simultaneous generic choices throughout the proof are justified by
requiring a finite product of nonzero minors, viewed as polynomials,
to be nonzero. Conditions involving an inverse diagonal matrix can be
included by clearing denominators.
\end{proof}

It follows that
\begin{align}
 \amb(S\cap D_1S)+\amb(S+D_1S)&\le\amb(S),\label{eq:clean}\\
 |\suppo(S)\setminus\inn(S+D_1S)|&\le 2(|\suppo(S)|-\dim S).\label{eq:sumdim}
\end{align}
Indeed both operations preserve the old inner set and enlarge neither
support. By \eqref{eq:sand} no coordinate contributes to both gaps.
For the second inequality use
$\dim(S\cap D_1S)\ge 2\dim S-|\suppo(S)|$.
For a family $(S_x)$ one may therefore choose either the sum for all
$x$ or the intersection for all $x$ to halve the average gap.

\subsection{Representing the spaces}\label{sec:ops}
We represent $S_x$ as $\pi(\ker M_x)$, allowing auxiliary variables.
The map $\pi$ is fixed and $M_x$ can be rectangular, with the same
form of dependence on $x$ as in \eqref{eq:decomp}.
The following operations use only copies of previous systems and fixed
linear maps.
\begin{enumerate}
\item Compose $\pi$ with a fixed map to take an image. For a direct
sum put the systems on the diagonal. Add the outputs to take a sum
of spaces, or impose equality of the outputs to take an intersection.
\item For an orthogonal complement use
$v\in S_x^\perp$ if and only if $\pi^\tr v=M_x^\tr u$ for some $u$.
Indeed $\im M_x^\tr=(\ker M_x)^\perp$.
\item Copies of a term belonging to one table can be combined by
taking a direct sum of the diagonal factors. The fixed factors embed
the copies in the required positions. Transposition interchanges
the two fixed factors and transposes them. Ranks and widths are
bounded by their respective sums, with the original labels.
\end{enumerate}

Partition the original vertices on each side into blocks of $b$ vertices,
keeping all copies of a vertex together. The output is a direct sum
over the blocks. An output block can use copies of other systems as
auxiliary equations. Distinct output blocks use disjoint variables.
The fixed matrices may vary with the block. All blocks use the same
tables of coefficients depending on $x$.

Pair the blocks on the two sides arbitrarily. For each pair take
$\costr_\ell b,\width_\ell b$ to bound the combined rank and diagonal
width of term $\ell$, uniformly in $x$. We may take
$\costr_\ell,\width_\ell\ge1$. Let $\sizec b$ bound the total number of
rows, columns and output coordinates for any pair. These bounds per
original vertex are preserved under merging equal numbers of blocks
by direct sums.

\subsection{Making copies}\label{sec:pack}
We now work towards Proposition~\ref{thm:main}. By adding isolated
vertices to each part up to the next power of two we may assume that
$n$ is a power of two. This reduces $\sigma_0$ by at most a factor of
four and cannot increase $\Delta$. An adjustment of $C_0$ suffices.

Write $X$ for the indices still in use, $h=|X|\le n$. Give each
original vertex on the two sides $r$ and $t$ copies, respectively, so
\[
        \Yn=Y\times[r],\qquad \Zn=Z\times[t].
\]
We use $y,z$ for copies and average over these sets unless otherwise
specified. The number of original vertices on each side remains $n$.
For each $x$ we have spaces
\[
       S_x\subseteq\R^{\Yn},\qquad T_x\subseteq\R^{\Zn}.
\]
From now on $U(x,y),V(x,z)$ denote the indicators of their outer sets.
We identify a set with its indicator when taking averages. Put
\begin{equation}\label{eq:ambient}
     p=\E U,\quad q=\E V,\quad
     d_*=\frac1n\E_x\big(\amb(S_x)+\amb(T_x)\big).
\end{equation}
For a set $F$ of pairs let $F_x$ denote its row at $x$.
For $F\subseteq X\times\Yn$ write
$\area(F)=r\E F=\E_x|F_x|/n$. On the other side put $\area(F)=t\E F$.
This normalization counts copies per original vertex and may exceed one.
For example, deleting $F$ from the first side costs at most
$\sum_x |F_x|$ row equations. Per index and per original vertex this
is exactly $\area(F)$, which explains the factor $r$.

Keep a family $\asgn\subseteq X\times\Yn\times\Zn$ whose members
project to $\TT$ and satisfy $y\in\inn(S_x)$ and $z\in\inn(T_x)$.
We may keep only some copies of a designated triangle. Write
\[
                   \sigma=n\E\one_{\asgn}=\frac{|\asgn|}{hnrt}.
\]
For fixed $x,y$ the third coordinate has at most $t$ choices, since
its original vertex is determined. Thus $\sigma\le p$ and similarly
$\sigma\le q$. For a pair $y,z$ there is at most one possible $x$.

\subsection{Extracting matchings}
We shall need to bound the weight carried by pairs $yz$ that occur in
very few candidate rectangles. To apply Lemma~\ref{lem:sep}, write
$M_{S,x},M_{T,x}$ for the two systems and form
\begin{equation}\label{eq:stack}
                     H_x=\diag(M_{S,x}^\tr,M_{T,x}).
\end{equation}
Pad with zero rows and columns to a square matrix of order $D$ with
$n\le D\le C\sizec n$, ignoring new free coordinates in the outputs.
Term $\ell$ has rank at most $\costr_\ell n$, width at most
$\width_\ell n$ and at most $2^{s_\ell}$ labels. In the absence of
terms add a zero term with $\costr=\width=1$ and $s=0$.

Let $U'\le U,V'\le V$ be indicators and put
$d=\area(U-U')+\area(V-V')$. For $m=2^k\le h$,
$0<\eta\le2^{-30}$ and $0<\omega\le1$, put
\[
          G=1+\log\frac{32D}{n\omega},\qquad
          g_\ell^*=1+\log\frac{32\width_\ell}{\omega}.
\]
\begin{lemma}[Extraction of matchings]\label{lem:pack}
Suppose that, for a sufficiently large absolute constant $C_P$,
\begin{equation}\label{eq:packreq}
 k>C_P\left[\sum_\ell(1+\costr_\ell/\omega)
             \left(\sqrt{g_\ell^*(s_\ell+g_\ell^*)}+G\right)\right]^2.
\end{equation}
Let $L(x,y,z)\ge0$ be supported on $U'V'=1$ and satisfy
\begin{equation}\label{eq:marg}
       \E_z L\le r,\qquad \E_y L\le t,\qquad \E_x L\le n/m.
\end{equation}
If $\E_x U'V'\le\eta/m$ for every $yz$ with $\E_xL>0$, then
\begin{equation}\label{eq:pack}
                    \E L\le K(d+d_*+\eta)+\omega,\qquad K=2^{24}.
\end{equation}
\end{lemma}
\begin{proof}
Write $l=\E L$ and suppose $l>K(d+d_*+\eta)+\omega$.
Choose a uniformly random $m$-subset $I$ of $X$. For $x\in I$ select
each triple independently with probability $L(x,y,z)/(8nrt)$, which
is at most one by \eqref{eq:marg}. Discard every selected triple which
shares a pair of coordinates with another selected triple.

Conditional on the selection of a triple, the expected number of
other selections sharing its $xy$ pair is at most $\E_z L/(8r)\le1/8$.
The same bound holds for $xz$. For $yz$ it is at most
\[
                \frac{m}{h}\frac{h\E_x L}{8nrt}\le1/8 ,
\]
since each other index belongs to $I$ with conditional probability at
most $m/h$. The expected number selected before discarding is $mnl/8$.
Each survives with conditional probability at least $5/8$, so the
number $b$ surviving satisfies $\EE b\ge mnl/16$. At each $x$ the
surviving pairs form a matching $P_x$.

For each $x\in I$ cross out the rows and columns lost in passing to
$U',V'$. For every edge of another $P_{x'}$ in the rectangle
$U'(x,\cdot)\times V'(x,\cdot)$ cross out its row as well.
Conditional on the initial selection of the edge at $x'$, the expected
number of such other indices is at most $m\E_x U'V'\le\eta$ even
before discarding. If $e$ counts all crossed rows and columns and
$u=\sum_{x\in I}(\amb(S_x)+\amb(T_x))$, we have
\[
           \EE e\le mn(d+\eta l/8),\qquad \EE u=mn d_* .
\]
Consequently $\EE(b-u-4096e)>mnl/32$. Fix an outcome for which
$b-u-4096e>mnl/32$.

The first block of the left kernel and the second block of the right
kernel in \eqref{eq:stack} map onto $S_x,T_x$, respectively. Compose
the matching form $P_x$ with the two fixed output maps to obtain $C_x$.
For each edge whose endpoints belong to the inner sets, the two unit
vectors lift to the kernels. These edges give a permutation submatrix.
Thus the sum of restricted ranks is at least $b-u$. Setting the crossed
coordinates to zero costs total codimension at most $e$ and annihilates
all the other forms as required in \eqref{eq:vanish}.

In Lemma~\ref{lem:sep} we have $\beta\ge nl/(32D)\ge n\omega/(32D)$
and the codimension condition holds. With
$W_\ell=\width_\ell n/D$ and $d_\ell=\costr_\ell n/D$, we have
$g_\ell\le g_\ell^*$, $d_\ell/\beta\le32\costr_\ell/\omega$ and
$\Gamma\le G$. Now \eqref{eq:sep} contradicts \eqref{eq:packreq}.
\end{proof}

\section{The iteration}\label{sec:start}

\subsection{The potential and the choice of scale}
Initially all indices are present, $r=t=1$, the spaces are full,
each block consists of one original vertex, and $\asgn=\TT$. Put
\begin{equation}\label{eq:phi}
      \Phi=\log(pq/\sigma^3),\qquad
      H=\Phi_{\mathrm{init}}-\Phi,\qquad
      \Phi_{\mathrm{init}}=3\log(1/\sigma_0).
\end{equation}
We use $H$ at the start of an iteration until that iteration is
complete. Since $p,q\ge\sigma$, we have $\Phi\ge\log(1/\sigma)\ge0$.
At fixed copy numbers, suppose we keep a fraction $f$ of the indices
and fractions $\theta,u,v$ of the \emph{total sizes} of the designated
family and the two supports, respectively. Then
\begin{equation}\label{eq:gain}
                  \Phi_{\rm old}-\Phi_{\rm new}
                                  =\log\frac{\theta^3}{fuv}.
\end{equation}
Indeed the three densities $p,q,\sigma$ change by factors $u/f,v/f,\theta/f$.
This accounts for the advantage of concentrating on a small set of indices.

Choose an absolute constant $B$ sufficiently large, to be fixed last, and put
\[
      k(s)=2^{\lceil B(a_0+s)\rceil},\qquad
      m(s)=2^{k(s)},\qquad N_0=2^{\,2^{B^2 a_0}} .
\]
Suppose, towards a contradiction, that
\begin{equation}\label{eq:contra}
                           n\ge N_0,\qquad \Delta\le1/N_0 .
\end{equation}
We will show that every iteration decreases $\Phi$ by at least a fixed
positive constant. For $n<N_0$ the trivial bound $\Delta\ge\sigma_0/n$
already implies \eqref{eq:main} after increasing $C_0$.

In estimates $C$ denotes an absolute constant which may change from
line to line and is independent of $B$ unless specified. For fixed
such constants, $0\le s\le Ca_0$ and $B$ sufficiently large,
\[
           2^{Ca_0}<m(s),\qquad m(s)^{(Ca_0)^C}<N_0^{1/100}.
\]
These comparisons hold uniformly for $a_0\ge2$, as is seen by taking
two logarithms. We verify the size requirements for each step in
Section~\ref{sec:costend}.

\subsection{Preparing an iteration}\label{sec:prepare}
The small constants $\lambda,\delta_0>0$ will be fixed in
Section~\ref{sec:window}. Take $\zeta>0$ sufficiently small in terms
of $\lambda$, and then $L_0$ sufficiently large in terms of $\zeta$.

\topic{Balancing the supports}
Choose powers of two $r'\in[1/p,2/p)$ and $t'\in[1/q,2/q)$.
To increase a copy number, take the requisite number of direct
summands of the whole side and copy the designated triples accordingly.
To decrease it, retain a uniform subset of the required size among
the copies of each original vertex, independently for different vertices.
Project the spaces onto these coordinates and restrict the family.
The new support is exactly the retained part of the old support.
Each retained unit vector remains available.

All three densities $p,q,\sigma$ have unchanged expectations.
Changing the choice at one original vertex affects each density by at
most $1/n$. In the case of $\sigma$, for example, an original $y$ is
paired with at most one original $z$ for each $x$, giving at most
$r't'$ triples at that $x$. Thus each variance is $O(1/n)$ by bounded
differences. At the start of each iteration already reached,
$\sigma\ge\sigma_0^3$ because $\Phi\le\Phi_{\rm init}$. We can therefore
fix choices changing all three quantities by at most a relative
$\zeta$. Relabel the parameters $r,t,p,q,\sigma$. The potential has
increased by at most $O(\zeta)$ and $rp,tq\in[1-\zeta,3]$.

\topic{Removing large rows}
Let $F$ consist of indices for which either support has size greater
than $L_0n$. Then $f=|F|/h\le6/L_0$. If $F$ carries at least a
fraction $\zeta$ of the designated family, keep only $F$ and end the
iteration. By \eqref{eq:gain} the net decrease is at least
\[
               \log(1/f)-3\log(1/\zeta)-O(\zeta)
                            \ge\tfrac12\log(1/f)\ge1
\]
for $L_0$ sufficiently large. Otherwise discard $F$. This costs
at most $O(\zeta)$ in potential and leaves $rp,tq\le4$.

\topic{Saving two larger spaces}
For each $S$ on the first side use \eqref{eq:sand} to form
\[
                      S^*=S+D_1 S,\qquad S^\circ=S\cap D_1 S .
\]
Do the same for $T$. Save $S^*,T^*$, whose supports have size at most
$L_0n$ in each row. Start work with $S^\circ,T^\circ$ and use
\eqref{eq:clean} repeatedly to reduce $d_*$ to at most $\delta_0\lambda$.
This takes a constant number of operations since the initial gap is
at most $8$. All designated triples are preserved. Writing $S,T$ for
the resulting spaces, we have, row by row,
\begin{equation}\label{eq:snapshot}
       \suppo(S)\subseteq\inn(S^*),\qquad
       \suppo(T)\subseteq\inn(T^*) .
\end{equation}
If either $rp$ or $tq$ is now less than $1/4$, end the iteration.
The corresponding quantity was at least $1-\zeta$ after balancing.
The other could increase by at most a factor $(1-6/L_0)^{-1}$, and
we kept at least a fraction $1-\zeta$ of the triples. Hence the net
decrease is at least one.

In the remaining case we call the iteration \emph{prepared}. At this point
\begin{equation}\label{eq:ready}
        1/4\le rp,tq\le4,\qquad d_*\le\delta_0\lambda,\qquad
                       \sigma\ge\sigma_0^3/2 .
\end{equation}
We save spaces only at prepared iterations. The eventual restriction
will shrink the support on one side and restore the other side to its
prepared state. Any earlier saved space can be copied or projected
using the same intervening choices. By \eqref{eq:snapshot} the adjusted
space still contains all unit vectors of the current support.

\topic{Bounds for a completed prefix}
Each prepared iteration will give a net decrease of at least
$c_0=\lambda/100$. Assume this only for the iterations already completed.
Their number is at most $3a_0/\min(c_0,1)$. When we keep $F$ alone,
$\log(1/f)$ is at most twice the decrease. In all other cases we lose
at most a fraction $6/L_0$ of the indices. The choice of copy numbers
and $\sigma\ge\sigma_0^3$ at the start now give
\begin{equation}\label{eq:prefix}
       0\le H\le3a_0,\quad h\ge 2^{-C a_0}n,\quad r,t\le 2^{C a_0}.
\end{equation}
These bounds still hold after discarding large rows in the current
iteration, with a change in $C$.

\subsection{Weights on candidate triangles}
Denote the three projections of the prepared family by $A,B',C$,
using a prime to distinguish $B'$ from the scale constant. Projection
to the original vertices gives
\begin{equation}\label{eq:true}
                         \E A B' C\le (n/h)\Delta .
\end{equation}

For fixed $x$ we would like to cover the edges $yz$ with
$U(x,y)V(x,z)C(y,z)=1$ by nonnegative endpoint weights $P(x,y),Q(x,z)$,
minimizing the sum of their squares subject to $P+Q\ge1$.
We need to measure the uncovered part as well. With $a_+=\max(a,0)$
and scale $m$, minimize
\[
      \tfrac12\sum_y P(y)^2+\tfrac12\sum_z Q(z)^2+
      \frac{m^3}{2nrt}\sum_{y,z} U(x,y)V(x,z)C(y,z)(1-P(y)-Q(z))_+^2 .
\]
The function is strictly convex, differentiable and coercive.
At the minimum the derivative with respect to $P(y)$ gives
$P(y)=m^3\sum_z UVC(1-P-Q)_+/(nrt)$, and similarly for $Q(z)$.
Writing the scaled deficit as $W$ gives
\begin{equation}\label{eq:weights}
       P=\frac1r\E_z W,\qquad Q=\frac1t\E_y W,\qquad
       W=m^3 UVC(1-P-Q)_+ .
\end{equation}
In particular $P,Q\ge0$. A value $P\ge1$ would force every weight
in its row to vanish, giving $P=0$. The column argument is identical.
For $\beta=\E W$ we obtain
\begin{equation}\label{eq:mass}
       0\le P,Q\le1,\qquad  r\E P=t\E Q=\beta\le\min(rp,tq).
\end{equation}
Start with $m=m(H)$. If $\beta<\lambda$, we use the same random graph
for all indices and introduce no new coefficient table
(Section~\ref{sec:light}). If $\beta\ge\lambda$, we start by sampling
on the $Z$ side, where $B'$ specifies the eligible points, and mark
neighbours on the $Y$ side. In each subsequent round we sample on the
side just marked. The eligible points are the candidates left unmarked
in the preceding round. We need to record the choices made in at most
two rounds (Section~\ref{sec:chain}).

\section{Small total weight}\label{sec:light}

We construct two spaces on each side. The minus space will be used at
the next step. The plus space contains every previously available unit
vector which is lost at this step. If many designated triangles lose an
endpoint at once, we shall keep the corresponding plus space.

\subsection{One step}
Let $b_0\le m$ be the old block size and put $b_1=m^{20}\le n$,
all three numbers being powers of two. Fix $0<\tau<1/2$. Use the weights
in \eqref{eq:weights} and write the supports of the outputs as
\[
           U^-=\suppo(S^-),\quad U^+=\suppo(S^+),\quad
           V^-=\suppo(T^-),\quad V^+=\suppo(T^+).
\]
\begin{lemma}\label{lem:light}
For all sufficiently large $m$, the four spaces $S^-,S^+,T^-,T^+$
can be constructed on blocks of size $b_1$ using a bounded number of
copies and transposes of old equations and fixed matrices. No support
increases, and
\begin{equation}\label{eq:capture}
      \inn(S)\setminus\inn(S^-)\subseteq\inn(S^+),\qquad
      \inn(T)\setminus\inn(T^-)\subseteq\inn(T^+).
\end{equation}
For a constant $C_1$ depending only on $\tau$,
\begin{align}
       \area(U^+)+\area(V^+)&\le C_1(\beta+d_*),\label{eq:lightar}\\
 r\E P\one_{P\ge\tau} U^-+t\E Q\one_{Q\ge\tau} V^-
                       &\le\beta/16+C_1d_* .\label{eq:lightmiss}
\end{align}
Given any $\epsilon>0$ we can also arrange that
\begin{equation}\label{eq:lighte}
      \frac1n\E_x(\amb(S^-)+\amb(T^-))\le\epsilon(\beta+d_*).
\end{equation}
The number of copies may depend on $\tau,\epsilon$, while $C_1$ is
independent of $\epsilon$.
\end{lemma}

\begin{proof}
\topic{A common sample}
For fixed $x$ put
\[
              w(y,z)=W(x,y,z)/(nrt),\quad
              M_x=\sum_{y,z} w(y,z),\quad \rho=m^3/(nrt).
\]
The row and column sums of $w$ are $P,Q$, and $\E_xM_x=n\beta$.
Independently permute the old blocks uniformly on each side, merge equal
numbers into blocks of size $b_1$, and pair the new blocks in order.
Only pairs within corresponding blocks are eligible. In each of $l$
independent rounds select each eligible edge of $C$ independently
with probability $\rho'=(n/b_1)\rho\le1$. Take the union $G_0$.
The pairing stays the same in all rounds. The unconditional probability
of selection in any one round is $\rho$ for each edge.

\topic{The two kernels}
To treat $S$, repeat each column of $G_0$ a positive integer $c$ times.
Let $F$ have independent generic coefficients in the allowed positions
and zeros elsewhere. Restrict the form to $S_x\times T_x^{\oplus c}$.
Write $r_x$ for its rank and denote the left and right kernels in the
original coordinates by
\[
       R_x=S_x\cap(F T_x^{\oplus c})^\perp,\qquad
       J_x=T_x^{\oplus c}\cap(F^\tr S_x)^\perp.
\]
Thus $\dim R_x=\dim S_x-r_x$. We claim that
\begin{equation}\label{eq:rankF}
                           \EE r_x\le(4+4c+2l)M_x .
\end{equation}
On the two supports there are at most $4M_x$ rows with $P\ge1/4$
and at most $4cM_x$ repeated columns with $Q\ge1/4$. On every remaining
edge of $C$ we have $w\ge\rho/2$. The expected number of such edges
sampled is at most $2lM_x$. The $c$ entries contributed by one edge
are in the same row and contribute rank at most one.

Choose bases of $S_x,T_x^{\oplus c}$ and apply \eqref{eq:der} to
each allowed coefficient of $F$. This gives
\begin{equation}\label{eq:zeroJ}
       y\in\suppo(R_x),\ yz\in G_0
                   \quad\Longrightarrow\quad
                 v_{z,j}=0\quad(v\in J_x,\ 1\le j\le c).
\end{equation}
Let $B_x$ be the set of columns in $\inn(T_x)$ with $Q\le1-\tau$
adjacent in $G_0$ to $\suppo(R_x)$. Their $c$ copies give independent
columns of the restricted form. Indeed a linear combination in the
right kernel must vanish by \eqref{eq:zeroJ}. On columns with
$Q\le1-\tau$ there are at most $2M_x/\tau$ rows with $P\ge\tau/2$,
and each remaining edge has $w\ge\rho\tau/2$. Applying the same rank
estimate to these columns and dividing by $c$ gives
\begin{equation}\label{eq:smallB}
                   \EE |B_x|\le \frac{2+2l}{c\tau} M_x.
\end{equation}

\topic{Large marginals left in the kernel}
For the analysis, independently retain each sampled edge in each round
as a witness with conditional probability $w/\rho$. This thinning can
be performed separately for each $x$. Given the blocks, an eligible
pair is a witness with probability $nw/b_1$. For a fixed row $y$ put
\[
       P'=\frac n{b_1}\sum_{z\ \text{in the paired block}}w(y,z)
\]
and define $Q'$ analogously. Then $\EE P'=P,\EE Q'=Q$, and
\begin{equation}\label{eq:variance}
    \operatorname{Var}(P')\le (m^3 b_0/b_1)P,\qquad
    \operatorname{Var}(Q')\le (m^3 b_0/b_1)Q.
\end{equation}
Indeed, condition on the location of the block of $y$. The total weight
in each opposite old block is at most $b_0t\rho\le m^3b_0/n$.
The indicators of inclusion of the old blocks have mean $b_1/n$ and
pairwise nonpositive covariance. Dropping the cross terms in the
variance and bounding each squared block weight by the maximum times
the block weight proves the first inequality. The other follows by
interchanging the sides.

If $P\ge\tau$, the probability of no witness is at most
$e^{-l\tau/2}+4m^3b_0/(b_1\tau)$, by first excluding $P'<P/2$.
A witness $yz$ forces $Q<1-\tau$. If $y\in\suppo(R_x)$, its column
must therefore belong to $B_x$ or to $\suppo(T_x)\setminus\inn(T_x)$.

Let $D_z$ count witnesses in column $z$, with repetitions across rounds.
Conditional on the blocks it is a sum of independent indicators with
conditional mean $lQ'$. For $Q'\le2$ the product generating function gives
$\EE[D_z2^{D_z}\mid\text{blocks}]\le2lQ'e^{2l}$.
For $Q'>2$ use the conditional mean and
$Q'\one_{Q'>2}\le2(Q'-Q)^2$. For any positive integer $u$ this gives
\[
        \EE[D_z\one_{D_z>u}]
                      \le(2le^{2l}2^{-u}+2lm^3 b_0/b_1)Q .
\]
Although $B_x$ depends on the sample, the number of witnesses in the
two sets of columns above is always at most
\[
                 u(|B_x|+\amb(T_x))+\sum_z D_z\one_{D_z>u}.
\]
Since $P\le1$, we obtain from \eqref{eq:smallB}
\begin{align*}
 \EE\!\sum_{y\in\suppo(R_x),\,P\ge\tau}P
 \le {}&u\amb(T_x)\\
 &+\left(e^{-l\tau/2}+\frac{u(2+2l)}{c\tau}
       +2le^{2l}2^{-u}+(4/\tau+2l)\frac{m^3 b_0}{b_1}\right)M_x .
\end{align*}
Choose $l$, then $u$, then $c$ sufficiently large, and finally $m$
large enough to make the parenthesis less than $1/256$.
Interchange the two sides and choose another generic matrix on the
same $G_0$. Average the sum of the two ranks and the sum of the two
residual weights over $x$. By Markov's inequality there is a common
outcome for which both are at most four times their respective
expectation bounds.

\topic{The two outputs}
Suppress $x$. For generic invertible diagonal matrices $D_1,D_2$ set
\[
     S_1=R+D_1R,\qquad S_2=S_1+D_2 S_1,\qquad
     S^+=S\cap(S_1^\perp+D_2^{-1}S_1^\perp).
\]
Apply \eqref{eq:sumdim} to $R\subseteq S$ and add the coordinates
of $\suppo(S)\setminus\suppo(R)$. Since $\dim R=\dim S-r_x$, we get
\[
 \begin{aligned}
 |\suppo(S)\setminus\inn(S_1)|
 &\le |\suppo(S)\setminus\suppo(R)|+2(|\suppo(R)|-\dim R)\\
 &\le 2(|\suppo(S)|-\dim R)\le 2(\amb(S)+r_x).
 \end{aligned}
\]
The space $S^+$ is supported on this difference. If
$y\in\inn(S)\setminus\inn(S_2)$, some vector in
$S_2^\perp=S_1^\perp\cap D_2^{-1}S_1^\perp$ is nonzero at $y$.
Apply \eqref{eq:sand} to $S_1^\perp$ and $D_2^{-1}$ to get $e_y\in S^+$.

Also $\amb(S_2)\le2(\amb(S)+r_x)$. Starting from $S_2$, use
\eqref{eq:clean} repeatedly until the average gap is as small as
required, and call the result $S^-$. This preserves all available
unit vectors and $\suppo(S^-)\subseteq\suppo(R)$. Repeat on the
other side. The rank estimates bound the two plus supports and the
initial gaps by $O_\tau(\beta+d_*)$ in the normalization of
\eqref{eq:ambient}. The residual weight estimate gives
\eqref{eq:lightmiss}, since $4\cdot2/256<1/16$. This proves all four
assertions. The matrix $F$ has no entries between different new
blocks. The operations in Section~\ref{sec:ops} use only a bounded
number of copies and $O((r+t)b_1)$ extra rows and columns per block.
\end{proof}

\subsection{Summing over a fixed number of steps}\label{sec:window}
Suppose the initial mass $\beta_0$ in a prepared iteration is less
than $\lambda$. Fix
\[
       \kappa=2^{32},\qquad L=16\kappa^2,\qquad
       \xi=2^{-1/L},\quad \tau=1/(8L),\quad \omega_i=\lambda\xi^i.
\]
Here $L$ is the length of an interval of steps. Let
$J_0=\lceil C_Ja_0\rceil$, where we choose $C_J$ at the end of
Section~\ref{sec:stop}. At step $0\le i<J_0$ take
\[
                           m_i=m(H+i/(4L)).
\]
The starting block size is at most $m_i$. For the first step this and
\eqref{eq:packreq} are checked in Section~\ref{sec:costend}. For later
steps we use $m_{i-1}^{20}\le m_i$.

Use subscripts $i$ for the current spaces, supports and weights, and
write $d_i$ for $d_*$. Start with $C^{(0)}=C$.
Use \eqref{eq:weights} on $U_i,V_i,C^{(i)}$, apply Lemma~\ref{lem:light},
and take $S_{i+1}=S_i^-,T_{i+1}=T_i^-$. For the analysis put
\[
               U'_i=U_i\one_{P_i<1/4},\qquad V'_i=V_i\one_{Q_i<1/4}.
\]
By \eqref{eq:mass} and the inequality $W_i\ge m_i^3/2$ on
$U'_iV'_iC^{(i)}=1$,
\begin{equation}\label{eq:prime}
 \area(U_i-U'_i)+\area(V_i-V'_i)\le8\beta_i,\qquad
                \E U'_i V'_i C^{(i)}\le8/m_i^3 .
\end{equation}
We shall apply Lemma~\ref{lem:pack} at step $i$ with $m=m_i$ and
$\eta=1/m_i$. To ensure its sparsity hypothesis for the later steps,
delete from $C^{(i)}$ every pair $yz$ with $\E_x U'_iV'_i>1/m_i^2$
and denote the remaining set by $C^{(i+1)}$. By \eqref{eq:prime} the
proportion of pairs deleted in $\Yn\times\Zn$ is at most $8/m_i$.
We need no equations to represent $C^{(i+1)}$.

\topic{Two simultaneous estimates}
With $C_1$ from Lemma~\ref{lem:light} and $C_2=16(\kappa+1)$ choose
\[
     0<\delta_0\le \min(1,1/(LC_1)),\qquad
     \epsilon(C_2+\delta_0)\le\delta_0\xi.
\]
Since $J_0=\lceil C_Ja_0\rceil$ and $B$ is chosen after $C_J$, we may
assume throughout that
\[
       1/m_i\le 1/m(0)\le\min\{2^{-30},\omega_{J_0}\}.
\]
We claim that at every step reached,
\begin{equation}\label{eq:decay}
                    d_i\le\delta_0\omega_i,\qquad
                    \beta_i\le C_2\omega_i .
\end{equation}
Both assertions hold initially. If they hold through step $i$,
\eqref{eq:lighte} gives the bound on $d_{i+1}$. We now prove the
mass bound at the last completed step using only gap bounds through
that step and the earlier mass bounds.

Form $\widehat W_j$ by setting $W_j$ to zero on rows where
$P_j\ge\tau$ and $U_{j+1}=1$, and columns where $Q_j\ge\tau$ and
$V_{j+1}=1$. By \eqref{eq:lightmiss},
\[
                    \E\widehat W_j\ge (15/16)\beta_j-C_1d_j .
\]
Consider completed steps $i<i'\le i+L$. For any fixed row, its
scaled marginal is at most one at the step at which it leaves the
support, and zero thereafter. While it stays in the support its
contribution is at most $\tau$. Thus each of the two scaled marginals
of the sum over $i<j\le i'$ is at most $1+L\tau<2$. Put
\[
                      L'=\tfrac12 U'_iV'_i\sum_{i<j\le i'}\widehat W_j .
\]
All summands are supported on $U_iV_i C^{(i+1)}=1$. Since the scaled
marginals of the half-sum are at most one, restricting it to $U'_iV'_i$
loses at most $8\beta_i$ in total. This loss is incurred only once.
Every pair in the support now has $\E_xU'_iV'_i\le1/m_i^2$.
The third marginal is at most $Lm_{i'}^3\le n/m_i$ by \eqref{eq:contra}.

Apply Lemma~\ref{lem:pack} to the systems at the beginning of step $i$
with $\eta=1/m_i$ and $\omega=\omega_i$. Since $LC_1\delta_0\le1$, we get
\[
     \frac{15}{32}\sum_{i<j\le i'}\beta_j-\omega_i-8\beta_i
                \le \E L'\le K(8\beta_i+d_i+1/m_i)+\omega_i .
\]
Using $1/m_i\le\omega_i$ and $d_i\le\delta_0\omega_i$, we obtain
\begin{equation}\label{eq:tail}
                      \sum_{i<j\le i'}\beta_j\le \kappa(\beta_i+\omega_i).
\end{equation}
When step $i+L$ is complete, the same estimate gives
$\beta_{i+L}\le \kappa(\beta_j+\omega_i)$ for every $i<j<i+L$.
Average these inequalities and apply \eqref{eq:tail} again to obtain
\[
        \beta_{i+L}
              \le \frac{\kappa^2}{L-1}(\beta_i+\omega_i)+\kappa\omega_i
              \le \tfrac18\beta_i+(\kappa+1)\omega_i .
\]
Since $\omega_{i+L}=\omega_i/2$, the right side is at most
$C_2\omega_{i+L}$ if $\beta_i\le C_2\omega_i$. For $0<i<L$ apply
\eqref{eq:tail} starting at zero. This proves \eqref{eq:decay}
using only the outputs constructed so far.

\subsection{Choosing the step at which to stop}\label{sec:stop}
For each designated triangle present at preparation, record on each side
the first step at which its endpoint leaves the inner set. Stop if the
fraction first lost on one side at step $i$ is at least
\[
                              v_i=\frac1{10(i+1)^2}.
\]
Keep the plus space on that side and restore the other side to its
prepared state. By \eqref{eq:capture} all these triangles can be kept.
By \eqref{eq:ready}, \eqref{eq:lightar} and \eqref{eq:decay}, the
fraction of the prepared support used by that plus space is at most
\[
               4 C_1(C_2+\delta_0)\lambda\xi^i.
\]
Choose $\lambda$ so small that this is at most
$2^{-2-(i+1)/(2L)}v_i^3$ for every $i$. This is possible since
$(i+1)^6\xi^{i/2}$ is bounded. By \eqref{eq:gain}, allowing for
the $O(\zeta)$ cost of preparation, the net decrease is at least
\begin{equation}\label{eq:lightgain}
                            1+(i+1)/(2L).
\end{equation}

Such a step must occur. Otherwise the fraction of designated triangles
lost on at least one side in the first $J_0$ steps is at most
$2\sum_i v_i<1/2$. At each step we delete at most a proportion
$8/m_i\le 8/m(0)$ of all pairs $yz$, and each pair belongs to at most one
designated triangle. The total loss in density from these deletions is
therefore at most $8J_0n/(h\,m(0))$.

At $i=J_0-1$, restricting to the primed supports costs at most
$8\beta_i$ more by \eqref{eq:prime}, since each pair $xy$ or $xz$
has at most $t$ or $r$ extensions, respectively. Multiply the indicator
of the surviving family by $n$. It satisfies \eqref{eq:marg}, since
$n/h\le n/m_i$ for the third marginal. Its pairs $yz$ lie in
$C^{(i+1)}$. Applying Lemma~\ref{lem:pack} with $\eta=1/m_i$ and
$\omega=\omega_i$ gives
\[
       \sigma/2\le 8(K+1)\beta_i+Kd_i+\omega_i+
                    \frac{K+8J_0 n/h}{m(0)} .
\]
By \eqref{eq:decay} we may first choose $C_J$ so that the first three
terms sum to less than $\sigma_0^3/16$. By \eqref{eq:prefix},
$n/h\le 2^{Ca_0}$ with $C$ independent of $B$. Since
$m(0)=2^{2^{\lceil Ba_0\rceil}}$, taking $B$ sufficiently large makes
the last term less than $\sigma_0^3/16$ as well. This contradicts
\eqref{eq:ready}.

\section{Large total weight}\label{sec:chain}

Suppose $\beta\ge\lambda$ at preparation. Throughout this section
$S,T,U,V,C$ keep their prepared values and $m=m(H)$. We first decide
which coordinates to keep. We defer the construction of the equations
for this choice to Section~\ref{sec:implement}.

\subsection{Alternating the two sides}
Start with $R_{-1}=B'$. In round zero sample from the $Z$ side,
accept some occurrences in $B'$ and mark their neighbours on the $Y$
side. Let $F_0$ be the set of marks and $R_0=U\setminus F_0$. In
round one sample on the $Y$ side using $R_0$ and mark neighbours on
the $Z$ side. Continue as follows.
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
Round & Source set & Target support & Unmarked set\\
\midrule
$0$ & $B'$ & $U$ & $R_0=U\setminus F_0$\\
$1$ & $R_0$ & $V$ & $R_1=V\setminus F_1$\\
$2$ & $R_1$ & $U$ & $R_2=U\setminus F_2$\\
$3$ & $R_2$ & $V$ & $R_3=V\setminus F_3$\\
\bottomrule
\end{tabular}
\end{center}
Each round starts afresh from the prepared target support. In particular
$R_2$ need not be contained in $R_0$. We are interested in the set
$R_0\cap F_2$ of points missed the first time and marked the second time.
Its area will be small. If it contains many designated endpoints, only
two conditions have to be recorded. The acceptance decisions can use
all available information about $x$, including the previous sets $R_j$.

Choose a large fixed integer $K_*$ and then a sufficiently large $A_*$.
Put
\begin{equation}\label{eq:stages}
        K_0=\lceil A_* a_0\rceil,\quad K_{j+1}=\lceil\log K_j\rceil,
       \qquad J=\min\{j:K_j\le K_*\}.
\end{equation}
Take $A_*$ large enough that $J\ge2$, and put
\[
         D_j=2^{K_j},\qquad M_j=m^{K_j^4}\quad(0\le j\le J),
                       \qquad M_{J+1}=m^4 .
\]
Here $D_j$ controls how many times we may use each accepted occurrence
and $M_j$ determines the sample size. We have $K_J\ge\log K_*$ and
$K_{J-1}\le2^{K_*}$. For $B$ sufficiently large we have, for any
fixed constant $C$ needed below,
\begin{equation}\label{eq:gaps}
  M_j\ge m^{200} M_{j+1}^{20}\quad (0\le j\le J),\qquad
  \max(D_0,r,t,L_0,2^{C a_0})\le m,\qquad M_0^{100}\le n .
\end{equation}

\subsection{Choosing the accepted occurrences}
Let $b_0\le m$ be the current block size. In round $j$ put $M=M_j$
and $D'=D_j$. Write $u,v$ for copies on the source and target sides,
respectively. Draw $M/b_0$ source blocks independently and uniformly
with replacement, including all their original vertices and copies.
Distinguish repeated occurrences. The sample is common to all indices.

Fix $x$. The occurrences in $R_{j-1}(x)$ are eligible. For a set $A_1$
of such occurrences let $N(A_1)$ be the union of their neighbourhoods
in $C$. Let $U_x^*$ denote the support of the saved space on the
target side in the \emph{current} iteration, of size at most $L_0n$.
Among eligible subsets choose $A_x$ maximizing
\begin{equation}\label{eq:hall}
         g|A_x|-|N(A_x)\cap U_x^*|,\qquad
                          g=\left\lceil D'n/M\right\rceil .
\end{equation}
Accept the occurrences in $A_x$. Put $F_j(x)=N(A_x)$, taking the full
neighbourhood, and define $R_j$ as above. We record two consequences.
\begin{enumerate}
\item At most $L_0M/D'$ eligible occurrences are rejected. Adding
all of them would increase the neighbourhood term by at most $L_0n$.
\item Every point of $F_j(x)\cap U_x^*$ can be assigned to an adjacent
accepted occurrence with at most $g$ points assigned to each.
Indeed, deleting $A_2\subseteq A_x$ can remove at most $g|A_2|$
points from this neighbourhood by maximality. Given any subset of
points to be assigned, let $A_2$ consist of all its neighbours in
$A_x$. Deleting $A_2$ removes the whole subset. This is Hall's
condition with $g$ slots at each accepted occurrence.
\end{enumerate}

\subsection{A second sample}
We need to estimate the number of source points with many neighbours
still in $R_j(x)$. The obstacle is that the target set $R_j(x)$ was
chosen after seeing the whole source sample. Put
\[
        \nu_j=\frac{1}{D_j^2 M_{j+1}^2},\qquad
        E_j(x)=\left\{u\in R_{j-1}(x):
                  |N(u)\cap R_j(x)|\ge \nu_j n\right\} .
\]
Conditionally on all previous rounds we claim that
\begin{equation}\label{eq:transfer}
           \EE |E_j(x)|/n\le C(L_0+1)/D_j\qquad\text{for every }x .
\end{equation}

\begin{proof}
Let $c_s,c_t$ be the source and target copy numbers. Independently
of the source sample, draw a second sample of
\[
                         l=\lceil 2c_t/\nu_j\rceil
\]
uniform target copies with replacement. Given the source sample, each
point of $E_j(x)$ has probability at least $1-e^{-2}$ of having a
neighbour in $R_j(x)$ among these target copies.

Now condition in the other order. Fix the second sample and, for every
subset $I$ of its positions, let $T_I$ consist of the points of
$R_{j-1}(x)$ adjacent to at least one position of $I$. Estimate
$|T_I|/n$ by the number of source occurrences in $T_I$ divided by $M$.
This is the average of $M/b_0$ independent observations, each the
number of such copies in a sampled block divided by $b_0$, lying in
$[0,c_s]$. By Hoeffding's inequality and a union bound, the probability
that any of these estimates has error exceeding $1/D'$ is at most
\[
                    2^{l+1}\exp\left(-\frac{2M}{b_0 c_s^2(D')^2}\right)
                              \le m^{-10}.
\]
Indeed $l\le3m^3M_{j+1}^2$ and the ratio in the exponent is at
least $M/m^5$, so \eqref{eq:gaps} applies.

We can now take $I$ to be the random set of positions in $R_j(x)$,
since the estimates hold simultaneously for every $I$. No occurrence
from $T_I$ can have been accepted, as its neighbour in $R_j(x)$
would then be marked. The estimate is therefore at most $L_0/D'$.
On the failure event use $|T_I|/n\le c_s$. Combining the two orders
of conditioning gives
\[
          (1-e^{-2})\EE |E_j(x)|/n
                     \le\EE |T_I|/n\le (L_0+1)/D'+c_s m^{-10}.
\]
This proves \eqref{eq:transfer}. The second sample has no further use.
\end{proof}

For $j<J$, condition on all choices through round $j$. Each
$u\in R_{j-1}(x)\setminus E_j(x)$ has probability at most
$M_{j+1}\nu_j$ of being marked next, since every adjacent copy in
$R_j(x)$ has expected multiplicity $M_{j+1}/n$ in the next sample.
As $|R_{j-1}(x)|\le L_0n$, it follows that
\begin{equation}\label{eq:overlap}
            \EE \area(R_{j-1}\cap F_{j+1})\le C(L_0+1)/D_j .
\end{equation}
Thus the region missed two rounds earlier and marked now has small area.

\topic{Fixing the samples}
By increasing $K_*$ we can make $\sum_{j=0}^J D_j^{-1/2}$ uniformly
small, since the $K_j$ decrease by iterated logarithms. By
\eqref{eq:transfer}, \eqref{eq:overlap} and Markov's inequality the
following hold simultaneously with failure probability at most $1/8$,
\begin{equation}\label{eq:thin}
 \area(R_{j-1}\cap F_{j+1})\le 2^{-K_j/2}\quad(0\le j<J),\qquad
 \area(E_J)\le 2^{-K_J/2}.
\end{equation}
We must also protect the designated triangles in round zero.
By a union bound and \eqref{eq:true},
\[
                       \EE\E A F_0\le t M_0\, (n/h)\Delta,
\]
since each copy in $B'$ has expected multiplicity $M_0/n$. Dividing
by $\sigma$ bounds the expected fraction of designated triangles hit.
By \eqref{eq:contra} and \eqref{eq:prefix} we can require this fraction
to be at most $\zeta$ with failure probability at most $1/8$.
We shall impose one further condition in Section~\ref{sec:implement}
with failure probability at most $1/8$.

\subsection{Which rounds should be kept?}\label{sec:choice}
The proportion of designated triangles hit in round one is at most
\[
                      \frac{\area(B'\cap F_1)}{t\sigma}
                             \le\frac{2^{-K_0/2}}{\sigma}\le\zeta
\]
by the choice of $A_*$. Say that a triangle is first hit in round $j$
if a corresponding endpoint is marked then and neither endpoint was
marked earlier. If some round $j\ge2$ first hits at least a fraction
$K_{j-1}^{-2}$ of the prepared family, choose the first such round.
The last visit to the same side was in round $j-2$, so all the
corresponding endpoints lie in
\begin{equation}\label{eq:smallinter}
                         R_{j-2}\cap F_j.
\end{equation}
Its area is at most $2^{-K_{j-1}/2}$ by \eqref{eq:thin}. We retain
only the unmarked condition of round $j-2$ and the marked condition
of round $j$.

Otherwise, by the choices of $\zeta$ and $K_*$ we have
\[
               2\zeta+\sum_{j=2}^J K_{j-1}^{-2}\le\lambda/2000 .
\]
Each of $R_{J-1},R_J$ then retains the corresponding endpoints of
at least a fraction $1-\lambda/2000$ of the family. Moreover,
\begin{equation}\label{eq:remaining}
        \E W\one_{R_{J-1}}\one_{R_J}
                      \le 2^{-K_J/2}+ L_0m^3\nu_J\le\lambda/4 .
\end{equation}
On $E_J$ use the marginal bound in \eqref{eq:mass}. Outside $E_J$
there are at most $L_0n$ source points per index and each has fewer
than $\nu_J n$ neighbours in $R_J$. Use $W\le m^3$ on these pairs
and recall that $M_{J+1}=m^4$. As $\E W\ge\lambda$, the sum of the
areas removed on the two sides is at least $3\lambda/4$. Each
initial area is at most four, so one side loses a fraction at least
$3\lambda/32$. We retain only the unmarked condition on this side
in the corresponding one of the last two rounds.

\section{Representing the chosen marks}\label{sec:implement}

For a chosen round we have to describe an arbitrary subset of a sample
of copies. Listing every copy in the equations would give a poor bound
on the diagonal width. Instead we use a saved space whose support on
the sample is small, and identify the accepted coordinates by their
moments. We then restrict the number of independent inputs to control
the rank.

\subsection{Which saved space to use}
Number only the prepared iterations $1,2,\ldots$ in chronological order.
Let $i$ be the current one and $H_i$ the value of $H$ at its start.
The decreases from iterations ending during preparation still count
towards $H$. For completed iterations we use the net decrease bound
$c_0=\lambda/100$ and the following estimate, which we verify for
the present iteration at the end of this section.

Let $d$ be the net decrease of an iteration. Measure $f,\theta,u,v$
from just after adjusting the copy numbers to the end of the iteration.
Then
\begin{equation}\label{eq:charges}
          \log(1/f)+\log(1/\theta)\le C d .
\end{equation}
For the case of retaining large rows alone this follows from
Section~\ref{sec:prepare}. Otherwise $f\ge1-6/L_0$. In
Section~\ref{sec:light} we have $\log(1/\theta)=O(1+\log(i'+1))$
at the stopping step $i'$, which is covered by \eqref{eq:lightgain}.
For the two outcomes of Section~\ref{sec:choice} we will obtain
$\theta\ge1/(2K_{j-1}^2)$ and $\theta\ge1-\lambda/1000$, respectively,
with net decreases at least $K_{j-1}/4$ and $c_0$. These estimates
are used only in subsequent iterations.
Balancing changes $\log p,\log q,\log\sigma$ by $O(\zeta)$.
Solving \eqref{eq:gain} for the support losses and using
\eqref{eq:charges} gives
\[
              \log(1/u)+\log(1/v)\le C d .
\]
Consequently the absolute changes in $\log p,\log q$ are at most
$Cd$ per iteration. Rounding the copy numbers up to powers of two
costs at most one extra bit, absorbed since $d\ge c_0$.

From preparation $l$ to preparation $i$, the product of all factors
by which copy numbers increase is at most
\begin{equation}\label{eq:growth}
                         2^{C(H_i-H_l)} .
\end{equation}
Indeed these adjustments are determined by the densities at the
beginnings of the iterations, so we sum the decreases starting at
$l$ and ending just before $i$. Projection removes copies without
increasing the support or the number of old equations.
The same estimate applies to a saved space.

For round $0\le j\le J$ take the largest $l\le i$ satisfying
\begin{equation}\label{eq:age}
                        l=1\quad\text{or}\quad H_{l-1}\le H_i-K_j .
\end{equation}
If $l<i$, failure of the condition for $l+1$ implies $H_i-H_l<K_j$.
This also holds for $l=i$. Take the saved space on the source side at
$l$, adjust it by the intervening copies and projections, and restrict
to the current indices. Write $Z_x^*$ for the resulting space. Then
\begin{equation}\label{eq:old}
       R_{j-1}(x)\subseteq\inn(Z_x^*),\qquad
       |\suppo(Z_x^*)|\le C_j n,\qquad C_j=2^{C K_j}.
\end{equation}
The inclusion follows from \eqref{eq:snapshot}, and the size bound
from the original row bound $L_0n$ and \eqref{eq:growth}. We may round
$C_j$ up. This space is still a direct sum over current blocks, since
we only merge blocks. In addition, every table used in it was introduced
no later than iteration $l-1$, hence at progress at most $H_i-K_j$.
The first saved space contains no such table. This second property
will control repeated copying in Section~\ref{sec:costend}.

\subsection{Specifying the accepted coordinates}
Take the direct sum of the restrictions of $Z_x^*$ to the sampled
source blocks, with separate summands for repeated blocks, and call
it $Z_x^{\rm sam}$. For $M=M_j$ put
\[
                        d=\lceil 2 C_j M\rceil .
\]
The mean support per original vertex is at most $C_j$. Applying
Hoeffding's inequality to the independent sampled blocks as in
Section~\ref{sec:chain}, with $C_j\ge1$, gives
\[
               \PP\big(|\suppo(Z_x^{\rm sam})|>d\big)
                            \le\exp(-2M/(b_0 c_s^2))\le M^{-10}.
\]
Call such an index exceptional on the source side. By Markov's
inequality the fraction of these indices can be made at most $M_j^{-3}$
in every round, with total failure probability at most
$\sum_jM_j^{-7}<1/8$. Impose this together with \eqref{eq:thin} and
the round zero condition. In the equations use an empty acceptance
set for a source exception, leaving the ideal marks $F_j$ unchanged.

\begin{lemma}[Moments of the accepted coordinates]\label{lem:mom}
There is a fixed matrix $P$ with $d$ rows and, for each $x$, a square
matrix $J_x$ of order $d$ such that, for nonexceptional $x$,
\begin{equation}\label{eq:moments}
                   v\in Z_x^{\rm sam},\qquad Pv=J_x w
\end{equation}
determines $v$ uniquely for each $w\in\R^d$. As $w$ varies, $v$
ranges over exactly the coordinate space of the accepted occurrences.
The matrix $J_x$ has a representation by one term of \eqref{eq:decomp}
with width and number of labels both at most $2d-1$.
\end{lemma}
\begin{proof}
Choose distinct real numbers $a_u$ for all sampled copy positions.
With $A_x$ understood to be empty on source exceptions, put
\[
       v(a)=(1,a,\ldots,a^{d-1})^\tr,\qquad
       P_{\cdot u}=v(a_u),\qquad
       J_x=\sum_{u\in A_x}v(a_u)v(a_u)^\tr .
\]
Any at most $d$ columns of $P$ are independent by the Vandermonde
determinant. For a nonexceptional $x$, $P$ is therefore injective
on the coordinate space of the whole support. The image of $J_x$
is the span of the accepted columns, since $\im(QQ^\tr)=\im Q$
over $\R$. These coordinates belong to $\inn(Z_x^{\rm sam})$ by
\eqref{eq:old}, proving existence, uniqueness and the image assertion.

The entries of $v(a)v(a)^\tr$ are powers of $a$ of degree at most
$2d-2$. Choose $2d-1$ distinct numbers $b_l$ and their Lagrange
interpolation polynomials $L_l$. Entrywise interpolation gives
\begin{equation}\label{eq:hankel}
      J_x=\sum_{l=1}^{2d-1}
                 \left(\sum_{u\in A_x} L_l(a_u)\right)v(b_l)v(b_l)^\tr .
\end{equation}
Use the inner sums as diagonal entries. Each label need only identify
$l$, and the same labels suffice for arbitrarily many copies of $J_x$.
\end{proof}

For example, suppose that of four positions only the second and fourth
occur in the support and both unit vectors are available. If $d=2$
and only the fourth is accepted, $\im J_x$ is spanned by $(1,a_4)^\tr$.
Since $(1,a_2)^\tr$ is independent of this vector, \eqref{eq:moments}
forces the second coordinate to vanish. The same $P$ can be used even
when the available positions vary with $x$.

\subsection{Transferring the marks to target blocks}
In the case of \eqref{eq:smallinter} use the rounds $j-2,j$.
Otherwise use just the chosen one of the last two rounds. Let $M_{\max}$
be the largest sample size among the chosen rounds. On each side
randomly permute the old blocks and merge them in equal numbers to size
\[
                              b=M_{\max}^{20}.
\]
Use the same merging for both rounds when two are needed. On the
unchanged side simply take direct sums.

For a chosen round use $j,M,D',g$ as before. Fix the Hall assignments
from Section~\ref{sec:chain}. For a target block $\mathcal B$ let
$n_x(u,\mathcal B)$ count the points of $\mathcal B$ assigned to an
accepted occurrence $u$. We require
\begin{equation}\label{eq:blockcap}
 |U_x^*\cap\mathcal B|\le2L_0 b,\qquad
 n_x(u,\mathcal B)\le g_b=\lceil2gb/n\rceil\quad(u\in A_x).
\end{equation}
For a fixed set of $a'$ target copies, the number in a random new block
has mean $a'b/n$ and variance at most $b_0c_t a'b/n$, by the proof of
\eqref{eq:variance}. For $a'\le g$, Chebyshev's inequality bounds the
probability of exceeding $g_b$ by $b_0c_t n/(gb)\le m^2M/b$.
For $a'\le L_0n$ the probability of exceeding $2L_0b$ is at most
$m^2/(L_0b)$. With at most $c_s M$ accepted occurrences in each of at
most two rounds, the failure probability for a fixed $x,\mathcal B$
is $O(m^3 M_{\max}^2/b)$. Fix a merging with failure fraction at most
$M_{\max}^{-7}$ over these pairs. Counting a source exception as a
failure on every target block gives total failure fraction below
$m^{-20}$.

\topic{The image on a target block}
In each new target block take $g_b$ copies of \eqref{eq:moments}
using the same sample and acceptance table. Use a fixed linear map $F$
from the direct sum of their $v$ variables to the target copies. Each
sample position gives $g_b$ columns. In each column take generic
coefficients at its neighbours in the block and zeros elsewhere.
Initially let the $w$ variables be free.

For a nonexceptional pair $x,\mathcal B$, Lemma~\ref{lem:mom} says
that the image is spanned by the columns of accepted positions.
After restricting to $U_x^*\cap\mathcal B$ it is exactly
\[
                         \R^{F_j(x)\cap U_x^*\cap\mathcal B}.
\]
Indeed the columns are supported there and \eqref{eq:blockcap}
assigns the indicated points to distinct columns. The resulting square
minor is a nonzero polynomial. Thus a single generic choice works for
all nonexceptional pairs.

\topic{Bounding the rank of the new term}
Replace the direct sum of \emph{all} the $w$ variables by $P_0w_0$,
where $w_0$ has only $\lceil2L_0b\rceil$ coordinates and $P_0$ is
fixed and generic. On a nonexceptional pair the map from $w$ to $v$
is linear and the restricted output has rank at most $\lceil2L_0b\rceil$.
For one pair we could lift an image basis to the columns of $P_0$.
The corresponding nonzero minors show that a generic $P_0$ preserves
all these images simultaneously.

Call the resulting output space $\mathcal J_x$ on the block, and let
$\Proj_A$ set coordinates outside $A$ to zero. We have proved
\begin{equation}\label{eq:realmark}
          \Proj_{U_x^*\cap\mathcal B}\mathcal J_x
                             =\R^{F_j(x)\cap U_x^*\cap\mathcal B}.
\end{equation}
The only new term depending on $x$ is
\[
                           (J_x^{\oplus g_b}) P_0 .
\]
Its rank is at most $\lceil2L_0b\rceil$, its diagonal width at most
$g_b(2d-1)$ and its number of labels at most $2d-1$, by
\eqref{eq:hankel}. The maps $F,P_0$ may differ between blocks.
The table $J_x$ is the same in all of them.

\subsection{Keeping either side of the condition}
Suppose the target is $Y$. Work block by block, with $S_x$ the
prepared space and $S_x^*$ its saved space. For the unmarked and marked
conditions, respectively, take
\begin{equation}\label{eq:sign}
              S_x\cap\mathcal J_x^\perp,\qquad
              S_x\cap\big(\mathcal J_x+(S_x^*)^\perp\big).
\end{equation}
On a good block the first space consists of the vectors of $S_x$
vanishing on $F_j(x)$, by \eqref{eq:realmark}. We claim that the
second consists of the vectors of $S_x$ supported on $F_j(x)$.
Indeed, \eqref{eq:snapshot} implies that every vector of $(S_x^*)^\perp$
vanishes on $\suppo(S_x)$. Thus within this support the second space
can use only marked coordinates. Conversely, given $v\in S_x$ supported
on the marks, choose $u\in\mathcal J_x$ agreeing with $v$ on all of
$U_x^*$ in the block by \eqref{eq:realmark}. Then $v-u$ is supported
outside $U_x^*$ and belongs to $(S_x^*)^\perp$. This proves the claim.
The other target side is identical.

When using two rounds, intersect the results of applying the two
conditions to the same prepared space. On good blocks all old inner
coordinates meeting the conditions remain inner. On bad blocks use
only containment in the original space. The excess support in units
of $\area$ is at most $m^{-19}$ since each copy number is at most $m$.
Discarding designated triples on bad blocks costs a relative fraction
at most $m^{-20}/\sigma\le m^{-19}$, since a fixed endpoint extends in
at most the opposite copy number of ways. Retain the designated
triples meeting the conditions on good blocks and restore the other
side to its prepared state.

\topic{The net decrease}
In \eqref{eq:smallinter} put $u=K_{j-1}$. By \eqref{eq:ready} the
fraction of the prepared support kept is at most
$4(2^{-u/2}+m^{-19})$. The fraction of the family kept is at least
$u^{-2}-m^{-19}\ge1/(2u^2)$. By \eqref{eq:gain}, including preparation,
the net decrease is at least
\begin{equation}\label{eq:largegain}
                        u/2-6\log u-O(1)\ge u/4
\end{equation}
for $K_*$ sufficiently large. In the case of \eqref{eq:remaining}
the corresponding fractions are at most $1-3\lambda/32+4m^{-19}$
and at least $1-\lambda/1000$. Thus the net decrease is at least
\[
      \log\frac{(1-\lambda/1000)^3}{1-3\lambda/32+4m^{-19}}-O(\zeta)
                             \ge\lambda/100=c_0 .
\]
This verifies \eqref{eq:charges} for the present iteration as well.

\section{Bounding the size of the systems}\label{sec:costend}

We verify that the blocks used above fit and that \eqref{eq:packreq}
holds whenever we apply Lemma~\ref{lem:pack}. Consider preparation $i$.
For each completed prepared iteration $l<i$ write
\[
                         \Delta_l=H_{l+1}-H_l\ge c_0 .
\]
This includes all intervening iterations ending during preparation.
Here $\Delta_l$ denotes a difference of potentials, while $\Delta$
without a subscript is the original triangle density.

\subsection{The first occurrence of a table}
Section~\ref{sec:light} introduces no table. Section~\ref{sec:chain}
contributes one for each round actually used, hence at most two.
Consider a table $\ell$ from round $j$ of preparation $l$. We have
\begin{equation}\label{eq:stagecost}
                         \log K_j\le C\Delta_l .
\end{equation}
If we used one of the last two rounds, then $K_j\le2^{K_*}$ and
$\Delta_l\ge c_0$. If round $j'$ triggered \eqref{eq:smallinter},
then $\Delta_l\ge K_{j'-1}/4$ by \eqref{eq:largegain}. Even the
earlier of the two rounds satisfies $\log K_{j'-2}\le K_{j'-1}$.

In the output block $M=M_j$ and $b\ge M^{20}$. As
$g=\lceil D_j n/M\rceil$, we have
\[
                 g_b M/b\le 2g M/n+M/b\le 5D_j .
\]
The rank is at most $\lceil2L_0 b\rceil$ and the width at most
$g_b(2d-1)$, where $d=\lceil2C_jM\rceil$ and $C_j=2^{CK_j}$.
The operations in \eqref{eq:sign} and the intersection of at most two
conditions cost a bounded number of copies. Since $s_\ell$ bounds
the logarithm of the label count, the initial bounds are
\begin{equation}\label{eq:birth}
   \costr_\ell\le C,\qquad
   \log\width_\ell\le C K_j,\qquad
   s_\ell\le C K_j^4 k(H_l)\le 2^{C\Delta_l} k(H_l).
\end{equation}
In particular the rank per original vertex is bounded by a constant
even if $g_b$ is large. This is where we used the single map $P_0$
on all the input variables together.

\subsection{Repeated use of a table}
Count each occurrence of a table in a system separately, normalizing
by the number of original vertices in the block. Merging blocks by
direct sum takes a weighted average of these bounds. The resulting
multiplicity multiplies the initial rank and width bounds in
\eqref{eq:birth}. It leaves $s_\ell$ unchanged.

From preparation $v$ to preparation $v+1$ direct reuse multiplies
the multiplicity by at most $2^{C\Delta_v}$. Indeed the copy adjustments
are covered by \eqref{eq:growth}. Saving spaces, reducing gaps and
the intervening iterations each require a bounded number of copies
per operation, with $O(\Delta_v)$ operations. In the small weight
case \eqref{eq:lightgain} likewise bounds the number of steps by
$O(\Delta_v)$. All direct uses of the target space in \eqref{eq:sign}
cost a bounded factor.

There are also at most two contributions from earlier saved spaces.
If a chosen round $j$ at $v$ uses the saved source at $u\le v$,
then \eqref{eq:age} gives
\begin{equation}\label{eq:skip}
               H_v-H_u\le K_j,\qquad
               K_j\le H_v-H_{u-1}\quad (u>1).
\end{equation}
Adjusting the saved space to the sample costs at most $2^{CK_j}$.
Repeating a sample of size $M$ a total of $g_b$ times per new block
costs a factor $g_bM/b\le5D_j$ per original vertex. Thus the contribution
from preparation $u$ to preparation $v+1$ along this route is multiplied
by at most
\[
                              2^{C(K_j+\Delta_v)} .
\]
The saved space at $u=1$ has no old tables.

\topic{Summing over all routes}
Fix a table introduced at $l$. Trace its occurrences at $i$ backwards.
A step goes from $v+1$ to some $u\le v$, with $u=v$ for direct reuse.
For $u>l$ the logarithm of the factor at this step is bounded by
\begin{equation}\label{eq:path}
               C\big((H_{v+1}-H_u)+(H_u-H_{u-1})\big).
\end{equation}
The first term suffices for direct reuse. For a saved source use
\eqref{eq:skip}. The final step from $l+1$ to the original occurrence
costs at most $C\Delta_l$ in the logarithm, since the table was absent
from every space saved before its introduction.

Along one route the intervals $[H_u,H_{v+1}]$ have disjoint interiors.
The intervals $[H_{u-1},H_u]$ are distinct consecutive gaps, also
within $[H_l,H_i]$. Hence the product along the route is at most
$2^{C(H_i-H_l)}$. There are a bounded number of choices at each step
and at most $(H_i-H_l)/c_0$ steps. Summing over routes gives the same
bound after increasing $C$. This explains the use of $H_{l-1}$ in
\eqref{eq:age}. Even if a recently saved space is used repeatedly,
each adjacent gap is counted at most once in the second sum.

\subsection{Matrix orders and block sizes}
A coarser estimate suffices for $\sizec$. By \eqref{eq:prefix} the
copy numbers are at most $2^{Ca_0}$, and $K_j\le Ca_0$. Between
consecutive preparations the direct operations use at most $2^{Ca_0}$
copies of old systems. The sampled operations satisfy the same bound
per original vertex by $g_bM/b\le5D_j$ and \eqref{eq:growth}.

The new rows and columns also satisfy this bound. A block of $b$
original vertices has $O((r+t)b)$ output coordinates. The moment
equations, the $v,w$ variables and the inputs and outputs of the fixed
maps require $O(g_b(d+c_s M)+L_0 b)\le 2^{Ca_0}b$ rows and columns.
Each step in Section~\ref{sec:light} adds at most $C(r+t)b$.
Over $O(a_0)$ iterations, even using the largest previous size at
each step, we obtain
\begin{equation}\label{eq:sizebig}
                    \log\sizec\le C a_0^2,\qquad
                    \log(D/n)\le C a_0^2 .
\end{equation}
This includes any steps already performed in the current iteration,
since $J_0=O(a_0)$. The constants are independent of $B$. The sample
size enters only through $g_bM/b$ and $d/M$.

Initially each block has size one. An iteration ending during
preparation requires no merging. If iteration $l$ ends at step $i'$
of Section~\ref{sec:light}, the final block size is
$m(H_l+i'/(4L))^{20}$. For large enough $B$,
\[
       m(H+i/(4L))^{20}\le m(H+(i+1)/(4L)).
\]
By \eqref{eq:lightgain}, $H_{l+1}-H_l\ge1+(i'+1)/(2L)$.
Thus the final size is at most $m(H_{l+1})$.

In Section~\ref{sec:chain} the new size is $M_{\max}^{20}$.
By \eqref{eq:stagecost} its logarithm is at most
$2^{C\Delta_l}k(H_l)\le k(H_{l+1})$ for large $B$. All these sizes
are within the comparisons following \eqref{eq:contra}. They are
powers of two, so the required mergers are possible.

\subsection{Verifying the extraction hypothesis}
At an internal step $j'$ of preparation $i$ where we use
Lemma~\ref{lem:pack}, put
\[
                  s=H_i+j'/(4L),\qquad \omega=\lambda\xi^{j'} .
\]
Consider a table $\ell$ introduced in round $j$ at $l<i$.
By \eqref{eq:birth}, the route bound and at most $j'$ additional
bounded factors in the present iteration, we have
\[
 \begin{split}
       1+\costr_\ell/\omega &\le 2^{C(s-H_l)},\\
       g_\ell^*=1+\log(32\width_\ell/\omega)
                       &\le C(K_j+1+s-H_l)\le 2^{C(s-H_l)},\\
       s_\ell &\le 2^{C(s-H_l)} k(H_l).
 \end{split}
\]
The second line uses \eqref{eq:stagecost}. Constants are absorbed
in the exponent since $s-H_l\ge c_0$. By \eqref{eq:sizebig},
$G\le Ca_0^2$. Hence each summand in \eqref{eq:packreq} is at most
\[
                      2^{C(s-H_l)}\sqrt{k(H_l)}.
\]
Here $\sqrt{k(H_l)}\ge2^{Ba_0/2}$ absorbs $G$. There are at most
two tables per preparation, and $H_{l+1}-H_l\ge c_0$. Divide the sum
in \eqref{eq:packreq} by $\sqrt{k(s)}$. It is bounded by
\[
       C\sum_{d=1}^\infty 2^{-(B/2-C)c_0d}
                           + C a_0^2 2^{-Ba_0/2}.
\]
The last term allows for a single dummy zero term when necessary.
Taking $B$ sufficiently large makes the expression less than
$1/\sqrt{C_P}$. Thus \eqref{eq:packreq} holds.

\begin{proof}[Conclusion of the proof of Proposition~\ref{thm:main}]
Fix the constants of Lemma~\ref{lem:pack} first. Choose $\kappa,L,\tau,\xi$
as in Section~\ref{sec:window}, obtain $C_1$ from Lemma~\ref{lem:light},
and then fix $\delta_0,\epsilon,\lambda$. Take $c_0=\lambda/100$,
followed by $\zeta,L_0,K_*,A_*,C_J$ and finally $B$.
Given any successful prefix, \eqref{eq:prefix}, the multiplicities of
the old tables, the current block size and \eqref{eq:packreq} are
available before choosing the next restriction. The present decrease
then proves \eqref{eq:charges}, \eqref{eq:stagecost} and \eqref{eq:birth}
as needed for future steps. Thus under \eqref{eq:contra} we can
always decrease $\Phi$ by at least $c_0$, contradicting $\Phi\ge0$.
This proves the proposition subject only to Lemma~\ref{lem:sep}.
\end{proof}

\section{Amplifying the separation}\label{sec:prune}

We return to Lemma~\ref{lem:sep}. Its proof is independent of the graph
iteration. All symbols in the next three sections refer to that lemma
or are defined anew. The purpose of passing to long words is to turn
\eqref{eq:vanish} into an estimate on the \emph{sum} of all the
unwanted matrices, even when they carry different auxiliary factors.

\subsection{Reducing the dimensions of the kernels}
Give index $x$ probability $r_x/(m\beta D)$. Discard indices satisfying
either of the conditions
\[
                   r_x<\beta D/8,\qquad e_x>r_x/256 .
\]
The two discarded masses are at most $1/8$ and $1/16$, respectively.
Since $r_x\le D$, at least $m\beta/2$ indices remain.

Partition $[0,D]$ into at most $1+16/\beta$ intervals of length at most
$\beta D/16$. Group the indices by the pair of intervals containing
$r_x$ and $\rk H_x$ and retain a largest group. Its size is
$m'\ge c\beta^3m$ for an absolute $c>0$. In this group put $r=\min r_x$
and $h_*=\min\rk H_x$. Then
\[
      r\le r_x\le2r,\qquad h_*\le\rk H_x\le h_*+r,\qquad e_x\le r/128.
\]

Add a fixed matrix $FG$ to $H_*$, where $F$ has $u$ columns and $G$ has
$u$ rows for $u=\max(0,D-h_*-2r)$. Since $u\le D-\rk H_x-r$, generic
$F,G$ simultaneously satisfy
\[
   \ker(H_x+FG)=U_x\cap\ker G,\quad
   \ker(H_x^\tr+G^\tr F^\tr)=V_x\cap\ker F^\tr .
\]
Indeed $\im F$ meets $\im H_x$ trivially and $F$ has full column rank.
The transpose gives the other equality. Both kernel dimensions are now
between $r$ and $2r$.

We may also ensure that the rank of $C_x$ on the new kernels is at least
$r$. For one $x$, choose $r$ vectors on each side with nonsingular
pairing and extend their spans to the required dimensions inside the
old kernels. Choose the restrictions of $G,F^\tr$ on the old kernels
so that the new kernels are these spaces. To see that this is an open
minor condition, consider
\[
                  \begin{pmatrix}
                      C_x&F&H_x\\ G&0&0\\ H_x&0&0
                  \end{pmatrix}.
\]
When $[F\ H_x]$ and $\bigl[\begin{smallmatrix}G\\H_x\end{smallmatrix}\bigr]$
both have rank $u+\rk H_x$, elimination gives rank $2(u+\rk H_x)$
plus the restricted rank of $C_x$. Thus a sufficiently large minor
must be nonzero, and the finite product argument gives a simultaneous
choice. Intersect the smaller spaces in \eqref{eq:vanish} with the new
kernels. The codimension of each intersection in its new kernel is
at most the codimension of the original subspace in the old kernel.

Relabel the group by $[m']$ and use $H_x,U_x,V_x,r_x$ for the updated
data. Put
\[
      \alpha=r/D\ge\beta/8,\qquad k=\log m'.
\]
In returning from $k$ to $\log m$ we lose only $O(\Gamma)$, which
can be absorbed in \eqref{eq:sep}.

\subsection{Words of constant composition}\label{sec:code}
If $k\le100(1+\log(1/\alpha))$ or $k\le\max_\ell a_\ell^2$, the
conclusion already follows. Hence assume that both bounds fail.
Let $t$ tend to infinity through multiples of $m'D$. We can choose a
set $\X\subseteq[m']^t$ in which each word contains every letter
exactly $t/m'$ times, two distinct words agree in at most $\alpha t/4$
positions, and
\begin{equation}\label{eq:rate}
                        \chi=\frac{\log|\X|}{t}\ge\alpha k/16 .
\end{equation}
Indeed the number of words with these multiplicities is at least
$(m')^t/(t+1)^{m'}$, since the balanced multinomial coefficient is
largest. Put $j=\lceil\alpha t/4\rceil$. After selecting a word,
discard all words agreeing with it in at least $j$ positions, including
itself. At most
\[
                 \binom tj(m')^{t-j}\le (4e/\alpha)^j(m')^{t-j}
\]
words are discarded at each choice. Taking logarithms and dividing
by $t$ gives a lower bound
$(j/t)(k-\log(4e/\alpha))-m'\log(t+1)/t$ for the rate. This proves
\eqref{eq:rate} for large $t$ with $m',D$ fixed.

For $\xx,\zz\in\X$ and a fixed $D$ by $D$ matrix $B$ to be chosen,
define
\[
 \begin{split}
     h&=\frac1D\sum_{i=1}^t\rk H_{x_i},\qquad
     d=\frac1D\sum_{i=1}^t r_{x_i},\\[-2pt]
        A_{\xx,\zz}
       &=\sum_{\substack{K,J\subset[t],\,K\cap J=\varnothing\\
                        |K|=h,\,|J|=d}}
                   \bigotimes_{i=1}^t M_i,\qquad
        M_i=\begin{cases}
                    H_{x_i}&i\in K,\\
                    C_{z_i}&i\in J,\\
                    B&i\notin K\cup J .
             \end{cases}
 \end{split}
\]
The multiplicities ensure that $h,d$ are integers independent of the word.
The kernel dimensions and restricted ranks give
\begin{equation}\label{eq:count}
                 \alpha t\le d\le t-h\le2\alpha t .
\end{equation}
Each $A_{\xx,\zz}$ has order $D^t$. We shall obtain a large rank
when the words agree and a common set of rows and columns covering all
entries for all the other words.

\subsection{Equal words}
\begin{lemma}\label{lem:diag}
One can choose a single $B$ such that, for every $\xx\in\X$,
\begin{equation}\label{eq:rankgood}
                \rk A_{\xx,\xx}\ge D^t/(t+1)^{3m'} .
\end{equation}
\end{lemma}
\begin{proof}
For each letter $x$ choose bases on both sides, divided into groups
$0,1,2$. Group $0$ complements the corresponding kernel and has size
$\rk H_x$. Within the kernels choose bases in which the restricted
form of $C_x$ has an invertible block of order $r_x$ on group $1$
and is zero elsewhere. A generic $B$ has an invertible block on group
$2$ for every $x$. Each requirement is a nonzero minor condition,
vacuous for an empty block. With stars for unrestricted entries, the
three matrices have the forms
\[
 H_x=\begin{pmatrix}\boxed{H_{00}}&0&0\\0&0&0\\0&0&0\end{pmatrix},
 \quad C_x=\begin{pmatrix}*&*&*\\ *&\boxed{C_{11}}&0\\ *&0&0\end{pmatrix},
 \quad B=\begin{pmatrix}*&*&*\\ *&*&*\\ *&*&\boxed{B_{22}}\end{pmatrix}.
\]

Fix $\xx$ and take the corresponding product bases. Restrict both row
and column strings to those with exactly $h$ positions of group $0$
and $d$ of group $1$. In any nonzero summand the positions of group
$0$ on both sides must be precisely $K$, since each $H$ factor uses
such a position on both sides. At the remaining positions both indices
lie in the kernels, so the positions of group $1$ on both sides must
be precisely $J$. The resulting submatrix is block diagonal over
$(K,J)$. Each block is a tensor product of invertible blocks.

Choose each basis index independently and uniformly. Among the $t/m'$
positions belonging to a given letter, require the counts of all three
groups to equal their means, which are integers. These counts maximize
the multinomial probability. Indeed if one count exceeds its mean and
another is below its mean, moving one occurrence from the former to
the latter increases the probability by the ratio of the two
multinomial terms. Groups of probability zero can be omitted.
There are at most $(t/m'+1)^3$ count vectors per letter. Thus the
probability of the required counts for all letters is at least
$(t+1)^{-3m'}$, giving \eqref{eq:rankgood}.
\end{proof}

\subsection{Unequal words}
Fix $\xx$ and change the bases. Group $0$ still complements the
kernels. Now take group $2$ to be bases of $V'_x,U'_x$ and group $1$
to complete them to bases of the kernels. For $z\ne x$ the $22$ block
of $C_z$ is zero by \eqref{eq:vanish}.

On each side discard all index strings for which either
\[
       \#\{\text{group }0\}>h+\alpha t/16
       \quad\text{or}\quad \#\{\text{group }1\}>\alpha t/16 .
\]
For uniform independent basis indices, the number in the kernels is
a sum of independent indicators with mean $\mu=t-h\in[\alpha t,2\alpha t]$.
The first event has probability at most
$\exp(-(\alpha t/16)^2/(2\mu))$ by the Chernoff lower tail bound.
The mean number in group $1$ is at most $\alpha t/128$. If $Z$ is a sum
of independent indicators with $\EE Z=\mu'$, then $\EE 2^Z\le e^{\mu'}$,
so the second probability is at most $e^{\alpha t/128}2^{-\alpha t/16}$.
For some absolute $c_1>0$ and all sufficiently large $t$ the total
discarded fraction on either side is at most $2^{-c_1\alpha t}$.

Consider an entry with neither index discarded. In a nonzero summand
the $H$ factors use $h$ group $0$ positions on each side. Outside $K$
at most $4\alpha t/16$ positions fail to have group $2$ on both sides.
For any $\zz\ne\xx$ at most another $\alpha t/4$ positions have
$z_i=x_i$. Since $|J|=d\ge\alpha t$, some position in $J$ has group
$2$ on both sides and $z_i\ne x_i$. The corresponding factor vanishes.

Crucially the discarded rows and columns depend only on $\xx$.
Consequently, for arbitrary $q$ by $q$ auxiliary matrices $S_{\zz}$,
\begin{equation}\label{eq:wrong}
     \rk\!\left(\sum_{\zz\ne\xx}A_{\xx,\zz}\otimes S_{\zz}\right)
                                      \le 2\cdot2^{-c_1\alpha t}qD^t .
\end{equation}
The factor two in the rank bound accounts for discarded rows and columns.
Adding the auxiliary index preserves their proportions.

\section{The cost of the individual terms}\label{sec:prices}

We next estimate the cost of specifying the factors $H_{x_i}$.
A direct expansion would charge for every occurrence of every table.
We shall first remove a small rank error, and then charge separately
for the choice of the positions of a table and for the width of its
diagonal at those positions.

\subsection{The tensor inequalities used in the proof}
Regard a real tensor as a finite array and assign a point of the plane
to each index. We call this assignment a placement. Indices at the
same point can be grouped. Write $\HH(T;\mathbf p)$ for the price of
$T$ at placement $\mathbf p$. The following are the properties we
use from OpenAI~\cite[Theorems 1.1, 5.3 and 6.1 and Proposition 5.2]{OAI}.
For a finite set $S$ of points let $W(S)$ be half the perimeter of
its convex hull, with the distance between the endpoints as the value
for a segment.

\begin{enumerate}
\item A linear map on indices at one point cannot increase the price.
Prices add under tensor products. In particular, contracting two indices
at the same point costs at most the sum of the original prices.
\item A common $q$-valued basis label on $S$ is the tensor
$\sum_{j=1}^q\bigotimes_{s\in S}e_j$. Its price is $W(S)\log q$.
In particular the price of a nonzero matrix between two points is
their distance times the logarithm of its rank, by reducing it to
an identity block.
\item If the same $q$-valued basis label is already present at each
point of $S$, copying it to a point $z$ increases the price by at most
 \[
                      (W(S\cup\{z\})-W(S))\log q .
 \]
The label may be correlated with the other indices. In particular,
copying to a point on a segment between existing copies costs nothing.
\item For $a$ tensors of the same format and placement on $S$, the
price of their sum is at most the largest price plus $W(S)\log a$.
Indeed ordinary summation is a local image of a direct sum, and the
compatible spectral functionals are additive on direct sums. The
zero tensor has price $-\infty$.
\item For a fixed nonzero tensor the price at the pointwise sum of
two placements is at most the sum of the two prices. This follows
from joint convexity and positive homogeneity in the positions.
\end{enumerate}

To send an index from one point to another we contract it at the
first point with one end of a two-point common label. If a local copy
is also needed, first apply $e_j\mapsto e_j\otimes e_j$ there.

\subsection{A rectangle}
For $q$ matrices $M_\xi$ of order $N$ consider the tensor
\[
     \sum_{\xi,i,j}M_\xi(i,j)
         e_\xi\otimes e_\xi\otimes e_j\otimes e_i .
\]
Place the indices in order at the upper left, lower left, upper right
and lower right corners of a rectangle of height $b$ and width $w$.
Denote the price by $p_{b,w}(M)$ and put $L_0=\log(qN)$. For $b>0$,
\begin{align}
      p_{b,0}(M)&=b\log\sum_\xi\rk M_\xi, \label{eq:flat}\\
      p_{b,w}(M)&\le bL_0+w^2(\log q)/b. \label{eq:generic}
\end{align}
For the first identity the matrix between the upper and lower points
is block diagonal in $\xi$. For the second, share $\xi$ on the left
edge and copy it to the midpoint of the right edge. The increase in
half-perimeter is $\sqrt{b^2/4+w^2}-b/2\le w^2/b$. Send each right
index a distance $b/2$ to that midpoint, where we may apply any
coefficient $M_\xi(i,j)$. If $M_\xi$ is independent of $\xi$, the two
vertical edges alone suffice and the last term can be omitted.

\topic{Reading a short label}
Suppose that both copies of $\xi$ on the left are already available.
To insert on the right a factor of order $D$ of the form
$F_\ell D_{\ell,\xi}K_\ell$, share its internal index of size at most
$W_\ell D$ on the right edge. At both ends this index determines the
same label, with at most $2^s$ values. Copy the label to the midpoint
of the left edge, where $\xi$ is available at no extra cost. Apply
the required coefficient there and the fixed factors at the right
endpoints. The additional price is at most
\begin{equation}\label{eq:read}
                    b\log D+b\log W_\ell+w^2s/b.
\end{equation}
Many factors can use the same left edge in parallel. We retain
$\log W_\ell$ with its sign, a point that will matter when we sum
over positions.

\subsection{Keeping the equal words}
Let $q=|\X|$ and identify the words arbitrarily with
$\mathbb Z/q\mathbb Z$. All additions of words below use this
identification. Let $S_{\zz}$ send $e_u$ to $e_{u+\zz}$, with $S_0$
the identity. For $\nu=0,1$ put
\begin{equation}\label{eq:shift}
       T^\nu_{\xx}= A_{\xx,\xx}\otimes S_{\nu\xx},\qquad
       M^\nu_{\xx}=\sum_{\zz\in\X}A_{\xx,\zz}\otimes S_{\nu\zz}.
\end{equation}
The matrices have order $N=qD^t$. We want the price of $T^\nu$.
It is useful first to evaluate $M^\nu$, since for fixed $K,J$ the
sum over $\zz$ makes the factors outside $K$, together with the
shift index, independent of $\xx$.

Expand each $H$ factor of $M^\nu$ according to \eqref{eq:decomp}. Put
\[
                 R_\ell=\min(1,4d_\ell+4\alpha).
\]
Discard every summand in which some $B_\ell$ occurs more than
$R_\ell t$ times, and denote the remaining sum by $\widetilde M^\nu$.
For an absolute $c_2>0$ and sufficiently large $t$ we claim that
\begin{equation}\label{eq:error}
     \rk\bigl(\widetilde M^\nu_{\xx}-T^\nu_{\xx}\bigr)
                  \le 2^{-c_2\alpha t} N
                   \qquad(\xx\in\X,\ \nu=0,1).
\end{equation}

The contribution of $M^\nu_{\xx}-T^\nu_{\xx}$ is covered by
\eqref{eq:wrong}. Fix $\xx,\ell$ and at output position $i$ choose a
basis beginning with a basis of $\im B_{\ell,x_i}$. Every discarded
term with too many occurrences of $\ell$ has image in the span of
strings choosing one of these initial basis vectors in more than
$R_\ell t$ positions. For independent uniform choices of the basis
indices, the expected number of such positions is
$\sum_{i=1}^t\rk B_{\ell,x_i}/D\le d_\ell t$. If $R_\ell<1$, the
exponential moment at base two bounds the fraction of these strings by
\[
                    e^{d_\ell t} 2^{-(4d_\ell+4\alpha)t}
                                              \le 2^{-4\alpha t}.
\]
For $R_\ell=1$ there are no such terms. The sum of these image spaces
over $\ell$ has relative dimension at most $L2^{-4\alpha t}$,
unchanged by the extra shift index. Since $L$ is fixed as $t\to\infty$,
this proves \eqref{eq:error}.

\subsection{A separate height for each term}\label{sec:cost}
Fix $b=1/8$, $L_0=\log(qN)$, and choose $w,h_\ell$ by
\begin{equation}\label{eq:w}
           w^2\chi=c_3\alpha,\qquad
           h_\ell=w\sqrt{(s_\ell+g_\ell)/g_\ell},
\end{equation}
where $c_3>0$ is a sufficiently small absolute constant. By
\eqref{eq:rate}, $w^2\le16c_3/k$. As $k>\max_\ell a_\ell^2$,
we may assume $w\le h_\ell\le b$. Order the terms by nondecreasing
$h_\ell$. We shall prove that for an absolute constant $C_1$,
\begin{equation}\label{eq:priced}
    p_{b,w}(\widetilde M^\nu)\le bL_0+
                   C_1tw\sum_{\ell=1}^L R_\ell a_\ell+o(t).
\end{equation}
Here the original instance is fixed while $t$ grows. An error
$O(L\log(t+1))$ will suffice.

Fix the positions of all terms numbered above $j$ and let $I$ be the
remaining positions. Retain the auxiliary shift index in the remaining
problem. The number of $H$ positions still needed is prescribed. Only
$H_*$ and the first $j$ terms are allowed at these positions, with the
same multiplicity bounds. We also sum over the positions of the $C$
factors, the filling factors $B$, and the word $\zz$. On the left we
retain the full label $\xx$. The right matrix has order $qD^{|I|}$.
We prove by induction that for every height $h'\ge h_j$ the price
of this problem is at most
\begin{equation}\label{eq:costind}
       h'\log(q^2D^{|I|})+C_1tw\sum_{\ell\le j} R_\ell a_\ell+o(t).
\end{equation}
For $j=0$ put $h_0=0$. All remaining terms combine to a fixed matrix
independent of $\xx$, so the first term suffices.

In the induction step work first at height $h_j$. Fix a set of $l$
positions at which $B_j$ occurs, with $l\le R_jt$. On the other
$|I|-l$ positions use the induction hypothesis at height $h_j$.
We already have both copies of the full label $\xx$ on the left.
By \eqref{eq:read}, adding the $l$ factors in parallel costs at most
\[
                 l\left(h_j\log D+h_j\log W_j+w^2s_j/h_j\right).
\]
The first term exactly restores the amount lost in replacing $|I|$
by $|I|-l$ in the leading term of \eqref{eq:costind}. Each coefficient
uses only the appropriate component of $\xx$. A zero subproblem can
be omitted.

First sum over position sets of a \emph{fixed} size $l$. With $v=l/t$
there are at most $\binom tl\le(e/v)^{vt}$ choices. The half-perimeter
of the rectangle is $h_j+w$, so the excess over the leading term and
the earlier errors is at most
\begin{align*}
 &l(h_j\log W_j+w^2s_j/h_j)+(h_j+w)tv\log(e/v)\\
 &\hspace{12mm}=tv\big(h_j\log(eW_j/v)+w\log(e/v)+w^2s_j/h_j\big).
\end{align*}
Interpret this as zero for $v=0$. Since $v\le R_j$,
\[
 \begin{split}
       v\log(eW_j/v)
       &\le R_j\log(e\max(1,W_j/R_j))\le C R_j g_j,\\
       v\log(e/v)&\le R_j\log(e/R_j)\le C R_j\Gamma .
 \end{split}
\]
For the first line, replace $W_j$ by $\max(W_j,R_j)$ and use
monotonicity, then use $R_j\ge\alpha\ge\beta/8$. This explains why
one must keep the negative term $h_j\log W_j$ when $W_j<1$ until
the two contributions have been combined.

By \eqref{eq:w},
$h_jg_j+w^2s_j/h_j\le2w\sqrt{g_j(s_j+g_j)}$. The excess is therefore
at most $C_1twR_j a_j$. Summing over all values of $l$ costs at most
$(h_j+w)\log(t+1)$ more. Extend the rectangle to height $h'$ by
sending the existing indices along the two vertical edges. This adds
$(h'-h_j)\log(q^2D^{|I|})$ and proves \eqref{eq:costind}.
The sum rule takes the maximum of the earlier errors, so each
induction step counts them only once. Taking $j=L$ and $h'=b$ in
\eqref{eq:costind} gives \eqref{eq:priced}.

\subsection{Subtracting the error}
Put $E^\nu=\widetilde M^\nu-T^\nu$. If it is nonzero, decompose the
placement into two rectangles of height $b/2$ and widths $0,w$.
Apply \eqref{eq:flat} and \eqref{eq:error} to the first and
\eqref{eq:generic} to the second. By subadditivity in the placements,
\[
     p_{b,w}(E^\nu)\le bL_0-\frac b2c_2\alpha t+\frac{2w^2\chi t}{b}.
\]
Choose $c_3$ so that $2c_3/b\le bc_2/2$. By \eqref{eq:w} the right
side is at most $bL_0$. The same estimate holds for a zero error.
By the sum rule, subtracting $E^\nu$ from $\widetilde M^\nu$ adds at
most $b+w<1$ to the upper bound in \eqref{eq:priced}. We conclude that
\begin{equation}\label{eq:Tbound}
             p_{b,w}(T^\nu)\le bL_0+
                     C_1 t w\sum_\ell R_\ell a_\ell+o(t).
\end{equation}

\section{Two placements of the same tensor}\label{sec:geom}

It remains to obtain a lower bound to compare with \eqref{eq:Tbound}.
The two shifts were chosen so that one placement exposes $u$ and
the other exposes $u+\xx$. Adding the placements brings the two
indices together, allowing us to recover $\xx$.

Consider five indices at points denoted by $P,Q,I,J,L'$. Here $I,J$
are point names. Define
\[
 \mathcal A=\sum_{\xx,j,l,u} A_{\xx,\xx}(l,j)
       e_{\xx}^P\otimes e_{j,u}^Q\otimes e_u^I
           \otimes e_{u+\xx}^J\otimes e_{\xx,l,u}^{L'} .
\]
Here $j,l$ range over $[D^t]$ and $u$ over $\mathbb Z/q\mathbb Z$.
Use the following two placements and their pointwise sum.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
& $P$ & $Q$ & $I$ & $J$ & $L'$\\
\midrule
First  & $(0,b)$ & $(w,b)$ & $(w,0)$ & $(w,-1)$ & $(w,-1)$\\
Second & $(0,b)$ & $(w,b)$ & $(w,-1)$ & $(w,0)$ & $(w,-1)$\\
Sum    & $(0,2b)$ & $(2w,2b)$ & $(2w,-1)$ & $(2w,-1)$ & $(2w,-2)$\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
                    dot/.style={circle,fill=link,inner sep=1.6pt}]
  \foreach \shift/\topmark/\bottommark/\name in
     {0/I/J/First,4.65/J/I/Second}{
    \begin{scope}[xshift=\shift cm]
      \draw[link!70] (0,1.9) -- (2,1.9) -- (2,0);
      \draw[link!55,dashed] (0,1.9)--(0,1.12)--(2,1.12)
                         (0,1.12)--(2,0);
      \node[dot,label=left:$P$] at (0,1.9) {};
      \node[dot,label=right:$Q$] at (2,1.9) {};
      \node[dot,label=right:$\topmark$] at (2,1.12) {};
      \node[dot,label=right:{$\bottommark,L'$}] at (2,0) {};
      \node at (1,-.52) {\name};
    \end{scope}}
  \begin{scope}[xshift=9.2cm]
    \draw[link!75] (0,1.9)--(2.65,1.9)--(2.65,0)--cycle
           (0,1.9)--(2.65,.78);
    \node[dot,label=left:$P$] at (0,1.9) {};
    \node[dot,label=right:$Q$] at (2.65,1.9) {};
    \node[dot,label=right:{$I,J$}] at (2.65,.78) {};
    \node[dot,label=right:$L'$] at (2.65,0) {};
    \node at (1.32,-.52) {Sum};
  \end{scope}
\end{tikzpicture}\par
\small The positions of $I$ and $J$ are interchanged. In the sum they
coincide. Distances are schematic.
\end{center}

\topic{Upper bounds for the two placements}
For the first placement use $T^0$ in \eqref{eq:Tbound} to obtain
$(l,u)$ at the lower right corner. For the second use $T^1$ to obtain
$(l,u+\xx)$ there. Leave a copy of the second component at that corner
and send the pair vertically to $L'$ at cost $\log N$. Send $\xx$
from the lower left corner to $L'$ at cost $\sqrt{1+w^2}\log q$.
In each case the remaining indices can now be computed locally at $L'$,
so the array produced is the same $\mathcal A$. Each price is at most
\begin{equation}\label{eq:single}
 (1+b)L_0+(\sqrt{1+w^2}-1)\chi t+
                      C_1 t w\sum_\ell R_\ell a_\ell+o(t) .
\end{equation}

\topic{A lower bound for the sum}
At the common position $(2w,-1)$ of $I,J$ apply the local map
$e_u\otimes e_{u+\xx}\mapsto e_{\xx}$. By \eqref{eq:rankgood} we may
take
\[
                   r_*=\left\lceil D^t/(t+1)^{3m'}\right\rceil
\]
and a fixed $D^t$ by $r_*$ matrix $R$ such that every $A_{\xx,\xx}R$
has full column rank $r_*$. Again this follows from the simultaneous
nonzero minor conditions.

At $Q$ apply $R^\tr$ to the $j$ index. At $L'$ the label $\xx$ is
already present, so on each $\xx$ block apply a left inverse of
$A_{\xx,\xx}R$ to the $l$ index, retaining $u$. This leaves two
independent common labels. The label $\xx$ of size $q$ is shared at
$P,(2w,-1),L'$. The label $(u,j')$ of size $qr_*$ is shared at $Q,L'$.
The half-perimeter for the first is
\[
           W_*=\frac{\sqrt{(2b+2)^2+4w^2}+\sqrt{(2b+1)^2+4w^2}+1}{2}.
\]
Thus the price at the sum placement is at least
\[
                       W_*\chi t+(2b+2)\log(qr_*).
\]
By subadditivity it is at most twice \eqref{eq:single}. Using
$\log(qr_*)\ge\log N-3m'\log(t+1)$, cancelling common terms and
dividing by $t$, we obtain
\[
   (W_*-2b-2\sqrt{1+w^2})\chi
        \le 2C_1 w\sum_\ell R_\ell a_\ell+o(1).
\]
The parenthesis on the left is at least $w^2/5$. Indeed, with $b=1/8$,
rationalize the differences of square roots and use $w\le1/4$.
After division by $w^2$ a lower bound is
\[
        \frac{2}{\sqrt{(9/4)^2+1/4}+9/4}
       +\frac{2}{\sqrt{(5/4)^2+1/4}+5/4}-1>\frac15.
\]

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:sep}]
Fix all the original data and let $t\to\infty$. The left side is at
least $c_3\alpha/5$ by \eqref{eq:w}, and $w\le4\sqrt{c_3/k}$ on
the right by \eqref{eq:rate}. Hence
\[
      k\le C_2\left(\sum_\ell(R_\ell/\alpha)a_\ell\right)^2
          \le C_3\left(\sum_\ell(1+d_\ell/\beta)a_\ell\right)^2 .
\]
Here we used $R_\ell\le4(d_\ell+\alpha)$ and
$\alpha\ge\beta/8$. Adding the $O(\Gamma)$ loss in the first reduction
proves \eqref{eq:sep}.
\end{proof}

\paragraph{Declaration of AI use.}
This paper was generated by GPT-6.3 Astra under the authors' direction. 
The authors take full responsibility for the content of this paper.

\pdfbookmark[1]{References}{refs}

\end{document}